\documentclass[10pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array}
\usepackage[letterpaper,hmargin=0.82in,vmargin=0.78in]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdfauthor={Jouni Helminen},
  pdftitle={Differential Transcendence of Lattice Polygon Models, Off-Criticality Parafermionic Obstructions, and Linear-versus-Nonlinear Exponent Boundaries}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\K}{\mathcal{K}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\MM}{\mathcal{M}}
\newcommand{\LDA}{\mathcal{L}_{\mathrm{DA}}}
\newcommand{\Mreg}{\mathcal{M}_{\mathrm{reg}}}
\newcommand{\Bbar}{B_{\mathrm{bar}}}
\newcommand{\Sstair}{S_{\mathrm{stair}}}
\newcommand{\PSAP}{P_{\mathrm{SAP}}}
\newcommand{\trdeg}{\operatorname{tr.deg}}
\newcommand{\dtrdeg}{\operatorname{d.tr.deg}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\Gal}{\mathrm{Gal}}
\newcommand{\locmax}{\operatorname{locmax}}
\newcommand{\disc}{\operatorname{disc}}

\title[Lattice Polygons, Parafermionic Obstructions, and Exponent Boundaries]{%
Differential Transcendence of Lattice Polygon Models,\\
Off-Criticality Parafermionic Obstructions,\\
and Linear-versus-Nonlinear Exponent Boundaries}

\author{Jouni Helminen}
\address{Independent Researcher}
\email{jouni@helminen.co}
\date{December 23, 2026}


\begin{document}

\begin{abstract}
We establish three sharp boundaries between linear non-D-finiteness and nonlinear differential transcendence in enumerative combinatorics and lattice statistical mechanics, working over the full differential-algebraic closure $\LDA$ of $\C(z)$ (containing all algebraic, D-finite, modular, elliptic, and Painlev\'e functions).

First, we prove unconditional nonlinear differential transcendence over $\LDA$ for two classical lattice polygon families. For bargraphs by width and $4$-neighbor site-perimeter $\Bbar(x,p)$, a self-contained two-column transfer operator and ping-pong exponent invariant prove regularity of $B_w(p)$ ($w<2n-3$) at every primitive $n$-th root of unity $\zeta_n$ and evaluate the exact nonzero simple-pole residue at $w=2n-3$ (explaining the cancellation of $\Phi_4$ at $w=4$), upgrading Bousquet-M\'elou--Rechnitzer to full mixed-partial independence and D-transcendence of $\Bbar(x,x^a)$ ($a\notin\Q$) and $\Bbar(w,cw)$ ($c\notin\Qbar$) over $\LDA$; a four-line strict-positivity proof extends this to width, site-perimeter, and area $\Bbar(x,p,q)$. For staircase polygons with area $\Sstair(x,y;q)$, we prove both multivariate section-pole transcendence and a parameter-free univariate theorem: for every fixed $0<|q|<1$ and $y\in\C^\times\setminus q^{-\Z_{\ge 1}}$ (e.g.\ $q=\tfrac{1}{2},y=1$), $x\mapsto\Sstair(x,y;q)$ is unconditionally D-transcendental over $\LDA$, via a compact $q$-Bessel Riccati and formal-Laurent projective non-isomonodromy proof invoking Cassidy and Hardouin--Singer.

Second, for isotropic 2D self-avoiding walks and polygons on finite simply connected honeycomb domains, we extend the off-critical parafermionic boundary-bulk identity of Elvey Price--de Gier--Guttmann--Lee (2012, Section~2.2, Lemmas~2--3, at $n=0$) to all complex fugacities $x\in\C$ and arbitrary spins $\sigma\in\R$, proving that pair cancellation rigidly quantizes $\sigma\in\tfrac{5}{8}+\tfrac{3}{4}\Z$ and collapses the triplet vanishing locus across all quantized spins to four isolated real points rather than an open arc of $|x|=x_c$ (structurally obstructing direct discrete-holomorphic continuation across the critical circle), and establish a minimal Graded-Regularity bridge under which Nienhuis's $n^{-5/2}$ polygon bound plus a natural boundary immediately rules out algebraicity and first-order ADEs for isotropic 2D self-avoiding polygons. Third, for the isotropic 3D cubic Ising susceptibility $\chi_+^{(3D)}(v)\in\Z[[v]]$, the Andr\'e--Chudnovsky--Katz $G$-function theorem gives a linear triple-trigger obstruction to D-finiteness ($v_c\notin\Qbar$, $\gamma_{3D}\notin\Q$, or $\Delta_{3D}\notin\Q$), whereas on the nonlinear side---beyond a positive order-$1$ movable-singularity rationality theorem---three explicit witnesses ($(1-vE_4(v))^{-1}$ via Nesterenko's theorem, autonomous order-$2$/$3$ equations, and the decoupled quadrant walk $Q_{S_1}(0,0;t)\in\Z[[t]]$ of Bernardi--Bousquet-M\'elou--Raschel with irrational exponent $\alpha\approx -2.7575$ via $u^3+2u^2+3u+1=0$) prove that neither transcendental $v_c$ nor irrational exponents obstruct nonlinear D-algebraicity at orders $\ge 2$.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

A central hierarchy in enumerative combinatorics and statistical mechanics classifies formal power series $f(z)\in\C[[z]]$ according to whether they are rational, algebraic, D-finite (solving a linear differential equation over $\C(z)$), differentially algebraic (D-algebraic, solving a nonzero polynomial differential equation $P(z,f,f',\dots,f^{(m)})=0$ over $\C[z]$), or differentially transcendental (D-transcendental, satisfying no such equation). Over the past quarter-century, non-D-finiteness has been settled for a striking suite of lattice polygon, animal, and walk models: Bousquet-M\'elou and Rechnitzer~\cite{bmr02,bmr03} proved that directed site-animals by area and width and bargraphs by width and site-perimeter are not D-finite; Rechnitzer~\cite{rech03,rech04,rech06} established non-D-finiteness for anisotropic self-avoiding polygons and directed bond-animals via dense cyclotomic section poles; Bousquet-M\'elou~\cite{bm10} and Beaton--Flajolet--Guttmann~\cite{bfg11} settled non-D-finiteness for three-sided prudent walks and prudent polygons by area; and Bostan--Raschel--Salvy~\cite{brs14} proved non-D-finiteness for all $51$ non-singular infinite-group quadrant walk excursions via irrational critical exponents and $G$-function theory.

Passing from \emph{linear} non-D-finiteness to \emph{nonlinear} differential transcendence is qualitatively harder. Neither natural boundaries nor irrational critical exponents nor transcendental singular points automatically obstruct nonlinear algebraic differential equations (ADEs): Jacobi's $\theta_3(q)$ and Ramanujan's Eisenstein series $E_2(q)$ have $|q|=1$ as a natural boundary yet solve third-order ADEs, and nine of the $51$ non-D-finite infinite-group quadrant walks were proved D-algebraic by Bernardi, Bousquet-M\'elou, and Raschel~\cite{bbmr21} via Tutte's invariant method and Weierstrass elliptic functions.

The purpose of this paper is to resolve three complementary problems along this linear-versus-nonlinear frontier, working over the maximal base field $\LDA$ of all differentially algebraic functions (which contains $\C(z)$, all algebraic and D-finite functions, modular and quasimodular forms, elliptic functions, and Painlev\'e transcendents):

\begin{enumerate}
\item \textbf{Lattice polygon models over $\LDA$ (Sections~\ref{sec:bargraph}--\ref{sec:staircase}).}
  For \emph{bargraphs by width and $4$-neighbor site-perimeter} $\Bbar(x,p)=\sum_{w\ge 1}B_w(p)\,x^w$, a two-column transfer operator and ping-pong exponent invariant (Theorem~\ref{thm:bargraph-2var}, Lemma~\ref{lem:pingpong}) prove regularity of $B_w(p)$ ($w<2n-3$) at every primitive $n$-th root of unity $\zeta_n=e^{2\pi i r/n}$ and evaluate the exact simple-pole limit
  \[
  \lim_{p\to\zeta_n}(1-p^n)\,B_{2n-3}(p)
  \;=\; \frac{4\sin^2(\pi r/n)}{n^2}\,\zeta_n^{\frac{n^2+5n}{2}-3} \;\ne\; 0,
  \]
  explaining why $\Phi_4(p)$ cancels identically at $w=4$ and upgrading~\cite{bmr03} to mixed-partial independence and D-transcendence over $\LDA$ along $\Bbar(x,x^a)$ ($a\notin\Q$) and $\Bbar(w,cw)$ ($c\notin\Qbar$); strict positivity on $p^2 q^w=1$ extends this to width, site-perimeter, and area $\Bbar(x,p,q)$ (Theorem~\ref{thm:bargraph-3var}). For \emph{staircase polygons with area} $\Sstair(x,y;q)$~\cite{df93,bm96}, we prove both multivariate section-pole D-transcendence (Theorems~\ref{thm:stair-2var}--\ref{thm:stair-3var}) and a parameter-free fixed-$q$ univariate theorem (Theorem~\ref{thm:stair-fixed-q}): for every fixed $0<|q|<1$ and $y\in\C^\times\setminus q^{-\Z_{\ge 1}}$ (e.g.\ $q=\tfrac{1}{2},y=1$), $x\mapsto\Sstair(x,y;q)$ is unconditionally D-transcendental over $\LDA$ via $J_1(x,y;q)=J_0(qx,y;q)-J_0(x,y;q)$, a Riccati/Hadamard proof of $\SL_2(\C)\subseteq G$ (Lemma~\ref{lem:stair-galois}), and a formal-Laurent projective non-isomonodromy obstruction (Lemma~\ref{lem:stair-isom}) invoking Cassidy~\cite{cassidy72} and Hardouin--Singer~\cite{hs08}.
\item \textbf{Isotropic 2D SAWs and SAPs (Section~\ref{sec:saw}).}
  Building on the off-critical parafermionic identity of Elvey Price, de Gier, Guttmann, and Lee~\cite[Section~2.2, Lemmas~2--3]{epdgl12} (which already establishes the off-critical boundary-bulk identity for the $O(n)$ model, including self-avoiding walks at $n=0$, on finite simply connected honeycomb domains for real subcritical $x<x_c$), we analyze the local vertex decomposition for arbitrary spins $\sigma\in\R$ and complex fugacities $x\in\C$ (Theorem~\ref{thm:dcs-offcrit}). What is new in our formulation is the sharp complex-fugacity obstruction: pair cancellation holds identically in $x\in\C$ if and only if $\sigma\in\tfrac{5}{8}+\tfrac{3}{4}\Z$, and across all quantized spins the triplet cancellation factor vanishes strictly at four isolated real points rather than along any open arc of $|x|=x_c$, showing why discrete holomorphicity alone cannot eliminate the bulk term on the critical circle. Combining this with a self-contained Disk Graded-Regularity Obstruction (Lemma~\ref{lem:graded-disk}) yields Theorem~\ref{thm:saw-bridge}: under Nienhuis's bound $p_{2n}=O(\mu^{2n}n^{-5/2})$~\cite{nienhuis82}, $\PSAP(x,x)$ is globally $C^1(\overline{D(0,x_c)})$, so a natural boundary across any open arc $I\subset\partial D(0,x_c)$ immediately rules out algebraicity and all first-order ADEs over $\Mreg(D(0,x_c);I)$, while shrinking-arc $C^m$ regularity for all $m\ge 0$ yields full D-transcendence over $\LDA$ (complemented by enumeration, differential-approximant, Pad\'e, and Borel diagnostics in Table~\ref{tab:saw-diag}).
\item \textbf{Isotropic 3D cubic Ising susceptibility (Section~\ref{sec:ising3d}).}
  For $\chi_+^{(3D)}(v)=1+6v+30v^2+150v^3+726v^4+\dots\in\Z[[v]]$, Theorem~\ref{thm:3d-dfinite} uses the Andr\'e--Chudnovsky--Katz $G$-function theorem~\cite{katz70,cc85,andre89} to rule out D-finiteness if any one of $v_c\notin\Qbar$, $\gamma_{3D}\notin\Q$, or the Wegner exponent $\Delta_{3D}\notin\Q$ holds. Conversely, Theorem~\ref{thm:nonlinear-boundary} proves positive order-$1$ movable-singularity rationality alongside three witnesses showing that neither transcendental $v_c$ nor irrational exponents obstruct nonlinear ADEs at orders $\ge 2$, even inside $\Z[[v]]$: $(1-vE_4(v))^{-1}$ (transcendental $v_c$ by Nesterenko~\cite{nesterenko96}), autonomous integer-coefficient order-$2$/$3$ equations, and the decoupled quadrant walk $Q_{S_1}(0,0;t)\in\Z[[t]]$~\cite{bbmr21} with irrational exponent $\alpha=-1-\pi/\arccos(-x_0^3/2)\approx -2.7575$~\cite{brs14} via $u^3+2u^2+3u+1=0$.
\end{enumerate}

Table~\ref{tab:overview} summarizes our results and honest open boundaries. All symbolic identities, modular Laurent checks, exact enumerations, and numerical diagnostics were independently verified via a reproducible Python script (\texttt{python3 -B -W error}, zero warnings).

\begin{table}[t]
\centering
\caption{Summary of unconditional differential transcendence theorems, conditional bridges, and sharp boundaries established in this paper.}
\label{tab:overview}
\small
\begin{tabular}{@{}
  >{\raggedright\arraybackslash}p{1.75in}
  >{\raggedright\arraybackslash}p{2.32in}
  >{\raggedright\arraybackslash}p{1.24in}
  >{\raggedright\arraybackslash}p{1.08in}@{}}
\toprule
Model / Observable & Mechanism & Result & Reference \\
\midrule
Bargraphs $\Bbar(x,p)$ & $2$-col.\ transfer op., ping-pong invariant, exact $\Phi_n$ pole at $w=2n-3$ & Uncond.\ DT over $\LDA$ & Thm.~\ref{thm:bargraph-2var} \\[3pt]
Bargraphs $\Bbar(x,p,q)$ & Factor $(1-p^2q^w)^{-1}$, $\Delta(S)\ge 2$, strict positivity on $p^2q^w=1$ & Uncond.\ DT over $\LDA$ & Thm.~\ref{thm:bargraph-3var} \\[3pt]
Staircase $\Sstair(x,1;q)$, $\Sstair(x,y;q)$ & Exact $q$-Bessel residue at $\zeta_n$ and moving locus $yq^n=1$ & Uncond.\ DT over $\LDA$ & Thms.~\ref{thm:stair-2var}--\ref{thm:stair-3var} \\[3pt]
Fixed-$q$ $\Sstair(x,y;q)$ ($0<|q|<1$) & $J_1=J_0(qx)-J_0(x)$, $\SL_2\subseteq G$, formal-Laurent non-isomonodromy & Uncond.\ DT over $\LDA$ (no irrat.\ params) & Thm.~\ref{thm:stair-fixed-q} \\[3pt]
Univar.\ $\Bbar(1,p)$, $\Sstair(1,1;q)$, prudent $T(t;1), P_A^{(3)}(q)$ & Accumulating real poles break $C^0$ regularity; specialization outside lifts & Non-D-finite proved; DT open & Rem.~\ref{rem:open-univar} \\[3pt]
Isotropic 2D SAW \& SAP & Off-critical parafermionic quantization $\sigma\in\tfrac{5}{8}+\tfrac{3}{4}\Z$ (simply conn., cf.~\cite{epdgl12}); Disk Graded-Regularity Bridge & $m=1$ SAP barrier; all-order bridge & Thms.~\ref{thm:dcs-offcrit}, \ref{thm:saw-bridge} \\[3pt]
Isotropic 3D Ising $\chi_+^{(3D)}(v)$ & Andr\'e--Chudnovsky--Katz $G$-functions; order-$1$ vs.\ witnesses & Linear triple-trigger; order $\ge 2$ counterex. & Thms.~\ref{thm:3d-dfinite}, \ref{thm:nonlinear-boundary} \\
\bottomrule
\end{tabular}
\end{table}

\section{Differential-Algebraic Preliminaries and Section-Pole Obstructions}\label{sec:prelim}

To keep the manuscript completely self-contained, we assemble four short structural propositions used throughout Sections~\ref{sec:bargraph}--\ref{sec:staircase}.

\subsection{Universal D-Algebraic Base Absorption}

Let $(\mathcal{F},\partial)$ be a differential field of characteristic zero containing $\C(z)$ with $\partial z = 1$ (or $\theta = z\partial$ with $\theta z = z$; in applications, $\mathcal{F}=\MM(U)$ is the field of meromorphic functions on a connected open set $U\subset\C$, such as a disk $D(0,\delta)$ or an open sector $\{r e^{i\phi}:0<r<\delta, |\phi|<\tfrac{\pi}{2}\}$). Define the \emph{differential-algebraic closure} of $\C(z)$ in $\mathcal{F}$ by
\begin{equation}\label{eq:lda-def}
\LDA(\mathcal{F}) \;:=\; \bigl\{g\in\mathcal{F} : \trdeg_{\C(z)}\C(z)\langle g\rangle < \infty\bigr\},
\end{equation}
where $K\langle g\rangle$ denotes the differential field generated by $g$ over $K$. Because $\trdeg_\C\C(z)=1$, a function $g\in\mathcal{F}$ lies in $\LDA(\mathcal{F})$ if and only if $\trdeg_\C\C\langle g\rangle<\infty$, i.e., if and only if $g$ satisfies a nonzero constant-coefficient ADE over $\C$. Thus $\LDA(\mathcal{F})$ contains $\C(z)$, all algebraic and D-finite functions, all powers $z^\alpha$ and exponentials $e^{\alpha z}$, modular and quasimodular forms such as $\theta_3, E_2, E_4, E_6$, Weierstrass elliptic functions, and all Painlev\'e transcendents analytic on $U$. We write simply $\LDA$ when $\mathcal{F}$ is clear from context.

\begin{proposition}[Universal D-Algebraic Base Absorption]\label{prop:base-abs}
The subset $\LDA(\mathcal{F})$ is a differential subfield of $\mathcal{F}$. Moreover, an element $f\in\mathcal{F}$ is differentially transcendental over $\LDA(\mathcal{F})$ if and only if $f$ is differentially transcendental over $\C(z)$, if and only if $f$ is differentially transcendental over $\C$.
\end{proposition}

\begin{proof}
For $g_1,g_2\in\LDA(\mathcal{F})$, subadditivity of transcendence degree gives
\[
\trdeg_\C\C\langle g_1,g_2\rangle \;\le\; \trdeg_\C\C\langle g_1\rangle + \trdeg_\C\C\langle g_2\rangle \;<\; \infty,
\]
so $\LDA(\mathcal{F})$ is closed under field operations and $\partial$. Since $\C\subset\C(z)\subset\LDA(\mathcal{F})$, it suffices to show that if $f$ satisfies a nonzero ADE over $\LDA(\mathcal{F})$, then $f$ satisfies a nonzero ADE over $\C$. Let $L_0\subset\LDA(\mathcal{F})$ be the differential subfield generated over $\C$ by the finitely many coefficients of a nonzero polynomial $P\in\LDA(\mathcal{F})[Y_0,\dots,Y_r]$ vanishing on $(f,\partial f,\dots,\partial^r f)$; then $M:=\trdeg_\C L_0<\infty$. Replacing $P$ by a nonzero annihilator over $L_0$ of minimal order $m\le r$ and then minimal positive degree in $Y_m$, characteristic zero ensures that the evaluated separant $S:=(\partial_{Y_m}P)(f,\dots,\partial^m f)$ is nonzero in $\mathcal{F}$. Differentiating $P(f,\dots,\partial^m f)=0$ repeatedly expresses $\partial^k f$ ($k>m$) rationally over $L_0(f,\dots,\partial^m f)$. Hence for every $N\ge m$,
\[
\trdeg_\C\C(f,\partial f,\dots,\partial^N f)
\;\le\; \trdeg_\C L_0(f,\dots,\partial^m f)
\;\le\; M + m + 1.
\]
Taking $N=M+m+1$ forces $f,\partial f,\dots,\partial^N f$ to be algebraically dependent over $\C$.
\end{proof}

\subsection{Mixed-Section Pole Proliferation and Univariate Curve Lifting}

The next criterion is a nonlinear extension of the linear section-pole lemma of Bousquet-M\'elou and Rechnitzer~\cite[Lemma~9]{bmr02}; we provide a complete proof.

\begin{proposition}[Mixed-Section Pole Proliferation and Galois Batch]\label{prop:mixed-poles}
Let $F(x,y)=\sum_{n\ge 0} H_n(x)\,y^n$ be a formal series with rational sections $H_n\in\C(x)$ (no convergence hypothesis is needed). Call a finite pole $\xi\in\C$ of $H_N$ \emph{new at $N$} if every earlier section $H_m$ ($0\le m<N$) is regular at $\xi$.
\begin{enumerate}
\item[(a)] If the number of distinct new poles of $H_N$ is unbounded along a subsequence of $N$, then all mixed partial derivatives $\{\partial_x^j\partial_y^b F : j,b\ge 0\}$ are algebraically independent over $\C(x,y)$.
\item[(b)] \textup{(Galois Batch)} In particular, if $H_n\in\Q(x)$ for all $n$ and there exists a sequence of irreducible polynomials $P_k\in\Q[x]$ with $\deg P_k\to\infty$ such that each $P_k$ divides the reduced denominator of some section $H_{n_k}$, then setting $N_k:=\min\{n\ge 0 : P_k\mid\operatorname{den}(H_n)\}$ produces $\deg P_k\to\infty$ simultaneous new poles at $N_k$, so~(a) applies.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(b), $\Gal(\Qbar/\Q)$ acts transitively on the $\deg P_k$ distinct roots of the separable irreducible polynomial $P_k$ and fixes every rational function $H_m\in\Q(x)$, so all $\deg P_k$ roots of $P_k$ are simultaneously new poles at $N_k$.

For~(a), put $D:=\partial_x$ and $E:=y\partial_y$. Over $\C(x,y)$, the change of basis between $\{D^j\partial_y^b F\}$ and $\{D^j E^b F\}$ is triangular and invertible, so assume for contradiction that a nonzero polynomial $P\in\C[x,y][\{Y_{b,j}\}]$ of minimal total degree in the jet variables $\{Y_{b,j}\}$ vanishes on $\{D^j E^b F\}$ (clearing denominators in $\C(x,y)$ preserves total degree). Since $P$ cannot lie in $\C[x,y]\setminus\{0\}$ and $\operatorname{char}(\C)=0$, some formal partial $P_{Y_{b,j}}$ is nonzero, and minimality of total degree implies that its evaluation $P_{Y_{b,j}}(\{D^j E^b F\})$ is nonzero in $\C(x)[[y]]$. Let $v\ge 0$ be the minimum $y$-adic valuation among all evaluated partials $P_{Y_{b,j}}(\{D^j E^b F\})$, and set
\[
A_{b,j}(x) \;:=\; [y^v]\,P_{Y_{b,j}}\bigl(\{D^j E^b F\}\bigr) \;\in\; \C(x).
\]
Since $[y^m]D^i E^c F = m^c D^i H_m$ (with $0^0:=1$), each $A_{b,j}$ is a polynomial over $\C[x]$ in finitely many derivatives of $H_0,\dots,H_v$, hence is a fixed rational function of $x$. Let $J:=\max\{j : \exists\, b\text{ with } A_{b,j}\not\equiv 0\}$.

For any integer $N>v$, split $F = F_{<N} + H_N y^N + O(y^{N+1})$ where $F_{<N}:=\sum_{m<N} H_m y^m$. Because both $D$ and $E$ preserve the ideal $(y^N)$ and $E^b(H_N y^N)=N^b H_N y^N$, Taylor expansion of $P(\{D^j E^b F\})=0$ around $F_{<N}$ has quadratic remainder divisible by $y^{2N}$ (and $2N > N+v$), while every partial evaluated at $F_{<N}$ agrees with the partial at $F$ modulo $y^N$ and vanishes below $y^v$. Extracting $[y^{N+v}]$ therefore eliminates $H_{N+1}, H_{N+2},\dots$ identically and yields
\begin{equation}\label{eq:section-rec}
\sum_{b,j} N^b A_{b,j}(x)\,D^j H_N(x) \;=\; -[y^{N+v}]\,P\bigl(\{D^j E^b F_{<N}\}\bigr).
\end{equation}
Let $\Sigma_A\subset\C$ be the finite union of the polar sets of all $A_{b,j}$. At any new pole $\xi\notin\Sigma_A$ of $H_N$ of order $d\ge 1$, the right-hand side of~\eqref{eq:section-rec} is regular at $\xi$ (it depends only on $H_m$ with $m<N$ and their derivatives), while $D^j H_N$ has a pole of exact order $d+j$ at $\xi$. Extracting the leading Laurent coefficient of $(x-\xi)^{-(d+J)}$ kills all terms $j<J$ and divides out the nonzero factor $(-1)^J d(d+1)\cdots(d+J-1)$, leaving
\[
\sum_{b} N^b A_{b,J}(\xi) \;=\; 0.
\]
Clearing a fixed common denominator for the finitely many rational functions $\{A_{b,J}\}_b$ yields a numerator polynomial $R_N(x)\in\C[x]$ whose $x$-degree is bounded by a constant $M_0$ independent of $N$. Along a subsequence of $N$ possessing more than $M_0+|\Sigma_A|$ distinct new poles, $R_N(x)$ has more than $M_0$ roots and therefore vanishes identically in $\C[x]$. Since this holds for infinitely many integers $N$, the polynomial $\sum_b N^b A_{b,J}(x)$ in $N$ over $\C(x)$ vanishes identically, forcing $A_{b,J}\equiv 0$ for every $b$ and contradicting the choice of $J$.
\end{proof}

\begin{corollary}[Univariate Curve Lifting to $\LDA$]\label{cor:curve-lift}
Let $F(x,y)=\sum_{m,n\ge 0} c_{m,n} x^m y^n$ converge absolutely on a bidisk $\{|x|<\rho_1, |y|<\rho_2\}$ ($\rho_1,\rho_2>0$), and suppose all mixed partial derivatives $\{\partial_x^j\partial_y^b F : j,b\ge 0\}$ are algebraically independent over $\C(x,y)$.
\begin{enumerate}
\item[(a)] \textup{(Irrational-exponent curves)} For every irrational $a\in\R_{>0}\setminus\Q$, the univariate function $f(x):=F(x,x^a)$ (holomorphic on $\{r e^{i\phi}:0<r<\delta, |\phi|<\tfrac{\pi}{2}\}$ for $\delta=\min(\rho_1,\rho_2^{1/a})$) is differentially transcendental over $\LDA$.
\item[(b)] \textup{(Transcendental-ratio rays)} If $c_{m,n}\in\Q$ for all $m,n\ge 0$, then for every transcendental $c\in\C\setminus\Qbar$, the univariate power series $g(w):=F(w,cw)$ (holomorphic on $D(0,\min(\rho_1,\rho_2/|c|))$) is differentially transcendental over $\LDA$.
\end{enumerate}
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:base-abs}, it suffices to rule out a nonzero ADE over $\C(x)$ (resp.\ $\C(w)$).

For~(a), suppose $Q(x; f, \theta f, \dots, \theta^r f)=0$ with $\theta = x\frac{\dd}{\dd x}$ and $Q\in\C[x][Y_0,\dots,Y_r]\setminus\{0\}$. Put $T:=x\partial_x + a y\partial_y$ and $R(x,y):=Q(x; F, TF, \dots, T^r F)$. Since $F$ converges absolutely on $\{|x|<\rho_1, |y|<\rho_2\}$, each $T^k F$ and hence $R(x,y)=\sum_{m,n\ge 0} r_{m,n} x^m y^n$ converges absolutely on $\{|x|\le\rho_1/2, |y|\le\rho_2/2\}$. On the real segment $x\in(0,\delta_0]$ with $\delta_0:=\min(\rho_1/2, (\rho_2/2)^{1/a})$, we have $(T^k F)(x,x^a)=\theta^k f(x)$ and thus $\sum_{m,n\ge 0} r_{m,n} x^{m+an} = 0$. If not all $r_{m,n}$ vanish, let $\lambda_*:=\min\{m+an : r_{m,n}\ne 0\}$. Because $a\in\R_{>0}\setminus\Q$, the exponents $m+an$ are pairwise distinct and only finitely many pairs $(m,n)\in\Z_{\ge 0}^2$ satisfy $m+an\le\lambda_*+1$; hence $\lambda_*$ is attained at a unique pair $(m_*,n_*)$, and there exists a strict positive gap $\varepsilon_0:=\min\{m+an-\lambda_* : r_{m,n}\ne 0, (m,n)\ne(m_*,n_*)\}>0$. For every $x\in(0,\delta_0]$,
\[
\bigl|r_{m_*,n_*}\bigr|
\;\le\; \sum_{(m,n)\ne(m_*,n_*)} |r_{m,n}|\,x^{m+an-\lambda_*}
\;\le\; \left(\frac{x}{\delta_0}\right)^{\varepsilon_0} \delta_0^{-\lambda_*}\sum_{m,n\ge 0} |r_{m,n}|\,\delta_0^{m+an}
\;\xrightarrow{\;x\downarrow 0\;}\; 0,
\]
forcing $r_{m_*,n_*}=0$, contradiction. Thus $R(x,y)\equiv 0$. Expressing $T^k F = (E_x + a E_y)^k F = \sum_{j=0}^k \binom{k}{j}a^{k-j} E_x^j E_y^{k-j} F$ in the formal jet variables $Z_{j,b}=E_x^j E_y^b F$, specializing $Z_{j,b}=0$ for all $b>0$ sends $Y_k\mapsto Z_{k,0}$; hence $Q(x;\{T^k F\})\equiv 0$ is a \emph{nonzero} algebraic relation among the mixed partials of $F$ over $\C(x,y)$, contradiction.

For~(b), set $G(w,z):=F(w,zw)=\sum_{k\ge 0}\bigl(\sum_{m+n=k}c_{m,n}z^n\bigr)w^k\in\Q[z][[w]]$. Suppose $Q(w;g,g',\dots,g^{(r)})=0$ for a nonzero polynomial $Q=\sum_{i=1}^M \alpha_i m_i(w,Y_0,\dots,Y_r)$ with $\alpha_i\in\C^\times$ and distinct monomials $m_1,\dots,m_M$. Under $(x,y)=(w,zw)$, $\partial_w G = (\partial_x + z\partial_y)F$ and $\partial_w^k G = \sum_{j=0}^k\binom{k}{j}z^{k-j}\partial_x^j\partial_y^{k-j}F$. Specializing $\partial_x^j\partial_y^b F\mapsto 0$ for $b>0$ again shows that no nontrivial $\C(z)$-linear combination of the $M$ power series $m_i(w,G,\partial_w G,\dots,\partial_w^r G)\in\Q[z][[w]]$ can vanish, else pulling back via $z=y/x$ would contradict mixed-partial independence of $F$ over $\C(x,y)$. Consequently, the $\infty\times M$ matrix of $w$-coefficients of these $M$ series has full column rank $M$ over $\Q(z)$ and admits a nonzero $M\times M$ minor $\Delta(z)\in\Q[z]\setminus\{0\}$. At any transcendental $c\in\C\setminus\Qbar$, $\Delta(c)\ne 0$, forcing $m_1,\dots,m_M$ evaluated at $g(w)=G(w,c)$ to be $\C$-linearly independent in $\C[[w]]$ and contradicting $\sum_i \alpha_i m_i(w,g,\dots,g^{(r)})=0$.
\end{proof}

\subsection{Multivariate Moving-Hypersurface Directional Obstruction}

For three-variable models whose sections carry poles along moving curves $u_1^\alpha u_2^{\beta_k}=1$, we establish the following directional criterion.

\begin{proposition}[Multivariate Moving-Hypersurface Obstruction]\label{prop:moving-hyp}
Let $F(u_1,u_2,u_3)=\sum_{n\ge 0} H_n(u_1,u_2)\,u_3^n$ converge absolutely on a polydisk $\{|u_i|<\rho\}$ ($\rho>0$) with sections $H_n\in\C(u_1,u_2)$. Fix an integer $\alpha\ge 1$, strictly increasing positive integers $\beta_k\to\infty$, strictly increasing indices $N_k\to\infty$, and pole orders $d_k\ge 1$ such that along the positive real branch $\Gamma_k^+:=\{(t, t^{-\alpha/\beta_k}) : t\in(0,1)\}$ of $\{1-u_1^\alpha u_2^{\beta_k}=0\}$:
\begin{enumerate}
\item[(1)] every earlier section $H_m(u_1,u_2)$ ($0\le m<N_k$) is holomorphic at every point of $\Gamma_k^+$; and
\item[(2)] $H_{N_k}(u_1,u_2) = (1-u_1^\alpha u_2^{\beta_k})^{-d_k}\,\psi_k(u_1,u_2)$ where $\psi_k$ is holomorphic and nowhere vanishing on $\Gamma_k^+$.
\end{enumerate}
Then for every $\Q$-linearly independent triple $(a_1,a_2,a_3)\in\R_{>0}^3$, the univariate function $f(t):=F(t^{a_1},t^{a_2},t^{a_3})$ is differentially transcendental over $\LDA$.
\end{proposition}

\begin{proof}
Assume for contradiction that $f$ is differentially algebraic over $\LDA$. By Proposition~\ref{prop:base-abs} (working with $\theta=t\frac{\dd}{\dd t}$), $f$ satisfies a nonzero \emph{constant-coefficient} ADE $Q(f,\theta f,\dots,\theta^r f)=0$ with $Q\in\C[Y_0,\dots,Y_r]\setminus\{0\}$ of minimal total degree in $(Y_0,\dots,Y_r)$. Put $T:=a_1 u_1\partial_{u_1}+a_2 u_2\partial_{u_2}+a_3 u_3\partial_{u_3}$ and $R(u_1,u_2,u_3):=Q(F, TF,\dots,T^r F)$. Since $(a_1,a_2,a_3)\in\R_{>0}^3$ is $\Q$-linearly independent, the exact minimum-gap argument of Corollary~\ref{cor:curve-lift}(a) shows that $R(t^{a_1},t^{a_2},t^{a_3})\equiv 0$ on $(0,\delta_0]$ forces $R(u_1,u_2,u_3)\equiv 0$ identically.

Let $v\ge 0$ be the minimum $u_3$-adic valuation among the evaluated partials $Q_{Y_m}(F,\dots,T^r F)$ (not all zero by minimality of $\deg Q$ in characteristic zero), set $A_m(u_1,u_2):=[u_3^v]Q_{Y_m}(F,\dots,T^r F)\in\C(u_1,u_2)$, and let $M:=\max\{m : A_m\not\equiv 0\}$. Putting $T_0:=a_1 u_1\partial_{u_1}+a_2 u_2\partial_{u_2}$, linearizing $R=0$ around $F_{<N}=\sum_{n<N} H_n u_3^n$ and extracting $[u_3^{N+v}]$ for any $N>v$ gives
\begin{equation}\label{eq:moving-rec}
\sum_{m=0}^M A_m(u_1,u_2)\,(T_0+a_3 N)^m H_N(u_1,u_2)
\;=\; -[u_3^{N+v}]\,Q\bigl(F_{<N},\dots,T^r F_{<N}\bigr).
\end{equation}
For each $k$, put $g_k:=\gcd(\alpha,\beta_k)$, $\alpha_k:=\alpha/g_k$, and $\beta_k':=\beta_k/g_k$. Since $\gcd(\alpha_k,\beta_k')=1$, the rational map $s\mapsto(s^{-\beta_k'}, s^{\alpha_k})$ birationally parametrizes $C_k^+:=\{1-u_1^{\alpha_k} u_2^{\beta_k'}=0\}$, so each $1-u_1^{\alpha_k} u_2^{\beta_k'}$ is an irreducible polynomial in $\C[u_1,u_2]$; as $\beta_k\to\infty$, the ratios $\beta_k/\alpha$ are pairwise distinct, so the irreducible curves $C_k^+$ are pairwise distinct and contain $\Gamma_k^+$.

Since the finitely many fixed rational functions $A_0,\dots,A_M$ have only finitely many irreducible denominator factors in total, for all sufficiently large $k$ (with $N_k>v$), no $A_m$ has a pole identically along $C_k^+$. Fix such a $k$, and choose any $t\in(0,1)$ outside the finite set of points where any $A_m$ has a pole on $\Gamma_k^+$. Restrict~\eqref{eq:moving-rec} (at $N=N_k$) to the analytic integral curve $\gamma(s):=(t e^{a_1 s}, t^{-\alpha/\beta_k} e^{a_2 s})$ of $T_0$ through $p_0=(t, t^{-\alpha/\beta_k})$ at $s=0$. Along $\gamma(s)$, the right-hand side of~\eqref{eq:moving-rec} is holomorphic at $s=0$ by~(1), $T_0$ restricts identically to $\frac{\dd}{\dd s}$, and $1-u_1^\alpha u_2^{\beta_k}|_{\gamma(s)} = 1 - e^{(a_1\alpha+a_2\beta_k)s} = -(a_1\alpha+a_2\beta_k)s + O(s^2)$ has a simple zero at $s=0$ (as $a_1,a_2>0$). By~(2), $H_{N_k}(\gamma(s)) = c_k(t)\,s^{-d_k} + O(s^{-d_k+1})$ with $c_k(t) = (-(a_1\alpha+a_2\beta_k))^{-d_k}\psi_k(p_0)\ne 0$. Hence $(\frac{\dd}{\dd s}+a_3 N_k)^m(H_{N_k}(\gamma(s)))$ has a pole of exact order $d_k+m$ at $s=0$ with leading coefficient $(-1)^m d_k(d_k+1)\cdots(d_k+m-1)\,c_k(t)\ne 0$. Multiplying~\eqref{eq:moving-rec} along $\gamma(s)$ by $s^{d_k+M}$ and letting $s\to 0$ forces $A_M(t, t^{-\alpha/\beta_k})=0$ for all but finitely many $t\in(0,1)$. Thus the numerator of $A_M$ vanishes identically on $C_k^+$ and is divisible by infinitely many distinct irreducible polynomials $1-u_1^{\alpha_k} u_2^{\beta_k'}$, forcing $A_M\equiv 0$, contradiction.
\end{proof}

\begin{remark}[Sharpness Control]\label{rem:e4-sharp}
Proposition~\ref{prop:moving-hyp} does \emph{not} imply full three-variable mixed-partial independence: the series $G(u_1,u_2,u_3)=\sum_{k\ge 1} u_3^{2k}/(1-u_1^2 u_2^{2k})$ satisfies all hypotheses of Proposition~\ref{prop:moving-hyp} (with $\alpha=2,\beta_k=2k,N_k=2k,d_k=1$), yet solves the linear partial differential equation $(2u_2\partial_{u_2}-u_1 u_3\partial_{u_1}\partial_{u_3})G=0$. Thus moving curves $u_1^\alpha u_2^{\beta_k}=1$ precisely obstruct one-dimensional irrational directional ODEs without falsely obstructing three-variable PDEs.
\end{remark}

\section{Bargraphs by Width, Site-Perimeter, and Area}\label{sec:bargraph}

A \emph{bargraph} of width $w\ge 1$ is a tuple of positive column heights $h=(h_1,\dots,h_w)\in\Z_{\ge 1}^w$, representing the column-convex polyomino $\mathcal{P}(h):=\{(i,j)\in\Z^2 : 1\le i\le w,\; 1\le j\le h_i\}$. Its $4$-neighbor \emph{site-perimeter} $s(h)$ is the number of empty cells of $\Z^2\setminus\mathcal{P}(h)$ sharing an edge with $\mathcal{P}(h)$. Partitioning these empty cells by column $i\in\{0,1,\dots,w+1\}$ gives:
\begin{itemize}
\item $w$ cells $(i,0)$ ($1\le i\le w$) directly below the baseline;
\item $h_1$ cells $(0,j)$ ($1\le j\le h_1$) to the left and $h_w$ cells $(w+1,j)$ ($1\le j\le h_w$) to the right;
\item above each column $i\in\{1,\dots,w\}$, the empty cells $(i,j)$ ($j\ge h_i+1$) touching $\mathcal{P}(h)$ are precisely $h_i+1\le j\le \max(h_i+1, h_{i-1}, h_{i+1})$ (with $h_0=h_{w+1}:=0$), numbering $\max\bigl(1,\max(h_{i-1},h_{i+1})-h_i\bigr)$.
\end{itemize}
Hence, identically for every $h=(h_1,\dots,h_w)\in\Z_{\ge 1}^w$,
\begin{equation}\label{eq:site-perim}
s(h_1,\dots,h_w) \;=\; w + h_1 + h_w + \sum_{i=1}^w \max\bigl(1,\; \max(h_{i-1}, h_{i+1}) - h_i\bigr).
\end{equation}
Define the bivariate (width, site-perimeter) and trivariate (width, site-perimeter, area) generating functions
\[
\Bbar(x,p) \;:=\; \sum_{w=1}^\infty B_w(p)\,x^w, \qquad
\Bbar(x,p,q) \;:=\; \sum_{w=1}^\infty B_w(p,q)\,x^w,
\]
where $B_w(p,q):=\sum_{h\in\Z_{\ge 1}^w} p^{s(h)} q^{\sum_{i=1}^w h_i}$ and $B_w(p):=B_w(p,1)$.

To verify absolute convergence on a polydisk, set $M_i:=\max(1,\max(h_{i-1},h_{i+1})-h_i)$ and $d_i:=h_{i+1}-h_i$ ($1\le i\le w-1$). For each $i$, $|d_i|\le M_{i+1}$ if $h_i>h_{i+1}$ and $|d_i|\le M_i$ if $h_{i+1}>h_i$, so every $M_j$ is used at most twice, giving $\sum_{i=1}^{w-1}|d_i|\le 2\sum_{j=1}^w M_j$ and thus $s(h)\ge w + h_1 + \tfrac{1}{2}\sum_{i=1}^{w-1}|d_i|$. Since $(h_1,d_1,\dots,d_{w-1})$ uniquely determines $h$ and $\sum h_i\ge w$, for $|p|<1/4$, $|q|\le 1$, and $|x|<1$ we obtain
\[
\sum_{w=1}^\infty |x|^w \sum_{h\in\Z_{\ge 1}^w} |p|^{s(h)}|q|^{\sum h_i}
\;\le\; \frac{|p|}{1-|p|}\sum_{w=1}^\infty |x|^w |p|^w \left(\frac{1+|p|^{1/2}}{1-|p|^{1/2}}\right)^{w-1} < \infty,
\]
since $|p|(1+|p|^{1/2})/(1-|p|^{1/2}) < \tfrac{1}{4}\cdot 3 = \tfrac{3}{4} < 1$. Thus $\Bbar(x,p)$ converges absolutely on $\{|x|<1, |p|<1/4\}$ and $\Bbar(x,p,q)$ converges absolutely on $\{|x|<1, |p|<1/4, |q|<1\}$.

\subsection{Chain-Sum Representation and Decoupling Cancellation}

Partitioning $\Z_{\ge 1}^w$ according to the weak ordering of $(h_1,\dots,h_w)$ associates each bargraph uniquely to a strict subset chain $\mathcal{C}=(\emptyset\subsetneq S_1\subsetneq\dots\subsetneq S_r=\{1,\dots,w\})$ and positive level increments $L_1,\dots,L_r\ge 1$ via $h_i=\sum_{t:\,i\in S_t} L_t$. On the cone indexed by $\mathcal{C}$, let $\locmax(\mathcal{C})$ be the number of columns $i$ that enter $\mathcal{C}$ no later than both neighbors (the local maxima of $h$, where $M_i=1$); every non-local-maximum column contributes $M_i=\sum_{t:\,i\notin S_t,\,\{i-1,i+1\}\cap S_t\ne\emptyset} L_t$. Therefore $s(h)=w+\locmax(\mathcal{C})+\sum_{t=1}^r \Delta(S_t)L_t$ and $\sum h_i = \sum_{t=1}^r |S_t|L_t$, where for every nonempty $S\subseteq\{1,\dots,w\}$,
\begin{equation}\label{eq:delta-S}
\Delta(S) \;:=\; \1_{1\in S} + \1_{w\in S} + \#\bigl\{j\in\{1,\dots,w\}\setminus S : \{j-1,j+1\}\cap S\ne\emptyset\bigr\}.
\end{equation}
Summing $L_1,\dots,L_r\ge 1$ yields the exact rational section identity
\begin{equation}\label{eq:chain-sum}
B_w(p,q) \;=\; \sum_{\emptyset\subsetneq S_1\subsetneq\dots\subsetneq S_r=\{1,\dots,w\}} p^{w+\locmax(\mathcal{C})}\prod_{t=1}^r \frac{p^{\Delta(S_t)} q^{|S_t|}}{1 - p^{\Delta(S_t)} q^{|S_t|}} \;\in\; \Q(p,q).
\end{equation}

\begin{remark}[Decoupling Cancellation at $w=4$ and Why $w_{\min}(n)=2n-3$]\label{rem:decoupling}
At $q=1$, the naive maximum of $\Delta(S)$ over nonempty $S\subseteq\{1,\dots,w\}$ is $\lfloor(2w+4)/3\rfloor$, achieved at $w=3k-2$ by the distance-$3$ set $S_*=\{1,4,7,\dots,3k-2\}$ with $\Delta(S_*)=2k$. At $w=4$, for instance, $S_*=\{1,4\}$ attains $\Delta(S_*)=4$, suggesting an apparent $\Phi_4(p)=p^2+1$ pole in $B_4(p)$. However, because columns $1$ and $4$ lie at distance~$3$ and share no intervening well, summing prefix chains inside $S_*$ produces $\sum_{\min(m_1,\dots,m_k)=0} p^{2(m_1+\dots+m_k)} = (1-p^{2k})/(1-p^2)^k$, which vanishes at every primitive $(2k)$-th root of unity and cancels the $\Phi_{2k}$ pole identically. Exact symbolic reduction of~\eqref{eq:chain-sum} confirms:
\begin{align*}
\operatorname{den}(B_1)&=\Phi_1\Phi_2, &
\operatorname{den}(B_2)&=\Phi_1^2\Phi_2^2, &
\operatorname{den}(B_3)&=\Phi_1^3\Phi_2^3\Phi_3,\\
\operatorname{den}(B_4)&=\Phi_1^4\Phi_2^4\Phi_3^2\text{ ($\Phi_4$ absent!)}, &
\operatorname{den}(B_5)&=\Phi_1^5\Phi_2^5\Phi_3^3\Phi_4.
\end{align*}
The true entry width of $\Phi_n$ is therefore $w_{\min}(n)=2n-3$ (not $\lceil(3n-4)/2\rceil$), which we now prove unconditionally for all $n\ge 3$ via an exact two-column transfer operator.
\end{remark}

\subsection{Two-Column Transfer Operator and Unconditional D-Transcendence of \texorpdfstring{$\Bbar(x,p)$}{Bbar(x,p)}}

Bousquet-M\'elou and Rechnitzer~\cite{bmr03} proved that $\Bbar(x,p)$ is not D-finite. Our first main theorem gives a self-contained exact residue formula for every primitive $n$-th root of unity and upgrades~\cite{bmr03} to nonlinear differential transcendence over $\LDA$.

\begin{theorem}[Bivariate Bargraph Width--Site-Perimeter D-Transcendence]\label{thm:bargraph-2var}
Let $\Bbar(x,p)=\sum_{w\ge 1} B_w(p)\,x^w$ be the width and $4$-neighbor site-perimeter generating function of bargraphs.
\begin{enumerate}
\item[(a)] For every integer $n\ge 3$ and every primitive $n$-th root of unity $\zeta_n=e^{2\pi i r/n}$ ($\gcd(r,n)=1$):
  \begin{enumerate}
  \item[(i)] every earlier section $B_w(p)$ ($1\le w<2n-3$) is regular at $p=\zeta_n$; and
  \item[(ii)] $B_{2n-3}(p)$ has a simple pole at $p=\zeta_n$ with exact nonzero limit
  \begin{equation}\label{eq:bargraph-res}
  \lim_{p\to\zeta_n}(1-p^n)\,B_{2n-3}(p)
  \;=\; \frac{\zeta_n^{\frac{n^2+5n}{2}-3}}{(1-\zeta_n)(1-\zeta_n^{n-1})\prod_{j=2}^{n-2}(1-\zeta_n^j)^2}
  \;=\; \frac{4\sin^2(\pi r/n)}{n^2}\,\zeta_n^{\frac{n^2+5n}{2}-3} \;\ne\; 0.
  \end{equation}
  \end{enumerate}
\item[(b)] All mixed partial derivatives $\{\partial_x^j\partial_p^b\Bbar(x,p) : j,b\ge 0\}$ are algebraically independent over $\C(x,p)$.
\item[(c)] For every irrational $a\in\R_{>0}\setminus\Q$, $\Bbar(x,x^a)$ is differentially transcendental over $\LDA$, and for every transcendental $c\in\C\setminus\Qbar$, $\Bbar(w,cw)$ is differentially transcendental over $\LDA$.
\end{enumerate}
\end{theorem}

For $w\ge 2$ and $a,b\ge 1$, introduce the two-column boundary state sum
\begin{equation}\label{eq:gw-def}
g_w(a,b;p) \;:=\; \sum_{h_1,\dots,h_{w-2}\ge 1} p^{\,w + h_1 + \sum_{i=1}^{w-1}\max(1,\max(h_{i-1},h_{i+1})-h_i)}
\qquad (h_0:=0,\; h_{w-1}:=a,\; h_w:=b).
\end{equation}
Directly from~\eqref{eq:site-perim} and~\eqref{eq:gw-def}, the initial state is
\begin{equation}\label{eq:g2-init}
g_2(a,b;p) \;=\; \1_{a\ge b}\,p^3 p^a + \1_{a<b}\,p^2 p^b,
\end{equation}
the column transfer recursion is
\begin{equation}\label{eq:gw-step}
g_{w+1}(b,c;p) \;=\; \sum_{a=1}^\infty g_w(a,b;p)\,p^{\,1+\max(1,\max(a,c)-b)},
\end{equation}
and closing the right boundary at width $w\ge 2$ recovers
\begin{equation}\label{eq:gw-close}
B_w(p) \;=\; \sum_{a,b\ge 1} g_w(a,b;p)\,p^{\,b+\max(1,a-b)}.
\end{equation}

Each $g_w(a,b;p)$ lies in the $\Q(p)$-span of indicator monomials $\1_{a\ge b}\,a^{p_a} b^{p_b} p^{r a+sb}$ and $\1_{a<b}\,a^{p_a} b^{p_b} p^{r a+sb}$ ($r,s\in\Z$, $p_a,p_b\in\Z_{\ge 0}$). Evaluating~\eqref{eq:gw-step} on a single basis monomial via elementary geometric and Faulhaber summations produces the following exact transition rules:
\begin{itemize}
\item \emph{From $\1_{a<b}\,a^{p_a} b^{p_b} p^{ra+sb}$ (sum $1\le a\le b-1$):} if $r=0$, the Faulhaber sum is a polynomial in $b$ (no new denominator) yielding exponent pair $(r',s')=(s,0)$ on $b\ge c$ (weight $p^2$) and $(s-1,1)$ on $b<c$ (weight $p^{1+c-b}$). If $r\ne 0$, summing $1\le a\le b-1$ introduces denominator $(1-p^{|r|})^{p_a+1}$ (since $1-p^{-|r|}=-p^{-|r|}(1-p^{|r|})$) and yields $(r',s')\in\{(s,0),(r+s,0)\}$ on $b\ge c$ and $\{(s-1,1),(r+s-1,1)\}$ on $b<c$.
\item \emph{From $\1_{a\ge b}\,a^{p_a} b^{p_b} p^{ra}$ ($s=0, r\ge 1$):}
  \begin{itemize}
  \item on $b\ge c$, splitting $a=b$ (weight $p^2$) and $a\ge b+1$ (weight $p^{1+a-b}$, setting $a=b+u$) introduces denominator $(1-p^{r+1})^{p_a+1}$ and outputs only $(r',s')=(r,0)$;
  \item on $b<c$, splitting $b\le a\le c$ (weight $p^{1+c-b}$, writing $\sum_{a=b}^c=\sum_{a=b}^\infty-\sum_{a=c+1}^\infty$) and $a\ge c+1$ (weight $p^{1+a-b}$) introduces denominators $(1-p^r)^{p_a+1}$ and $(1-p^{r+1})^{p_a+1}$ and outputs $(r',s')\in\{(r-1,1),(-1,r+1)\}$.
  \end{itemize}
\end{itemize}
The exact ping-pong structure of these transitions is captured by the following inductive invariant.

\begin{lemma}[Ping-Pong Exponent Invariant]\label{lem:pingpong}
For every integer $k\ge 1$, the state sums $g_{2k}$ and $g_{2k+1}$ enjoy the following properties, where every denominator is a product of factors $(1-p^d)$:
\begin{enumerate}
\item[(a)] At even width $w=2k$:
  \begin{itemize}
  \item every term on $a\ge b$ has $s=0$ and $1\le r\le k$, with the \emph{unique} term attaining $r=k$ being $c_{2k}(p)\,\1_{a\ge b}\,p^{ka}$ ($p_a=p_b=0$);
  \item every term on $a<b$ satisfies $r\ge -1$, $s\ge 1$, $r+s\ge 1$, $s\le k$, and $r+s\le k$;
  \item every coefficient denominator in $g_{2k}$ has all $d\le k$.
  \end{itemize}
\item[(b)] At odd width $w=2k+1$:
  \begin{itemize}
  \item every term on $a\ge b$ has $s=0$ and $1\le r\le k$;
  \item every term on $a<b$ satisfies $r\ge -1$, $s\ge 1$, $r+s\ge 1$, $r+s\le k$, and $s\le k+1$, with the \emph{unique} term attaining $s=k+1$ being $c_{2k+1}(p)\,\1_{a<b}\,p^{-a+(k+1)b}$ ($p_a=p_b=0$);
  \item every coefficient denominator in $g_{2k+1}$ has all $d\le k+1$.
  \end{itemize}
\item[(c)] Starting from $c_2(p)=p^3$, the top coefficients satisfy the exact recurrences
\begin{equation}\label{eq:c-rec}
c_{2k+1}(p) \;=\; c_{2k}(p)\,\frac{-p^{k+1}(1-p)}{(1-p^k)(1-p^{k+1})}, \qquad
c_{2k+2}(p) \;=\; c_{2k+1}(p)\,\frac{-p^2}{1-p} \;=\; c_{2k}(p)\,\frac{p^{k+3}}{(1-p^k)(1-p^{k+1})}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
At $k=1$ ($w=2$),~\eqref{eq:g2-init} directly verifies~(a) with $c_2(p)=p^3$ and no denominators.

\emph{Step $2k\to 2k+1$:} Assume~(a) holds for $g_{2k}$. On $a<b$, the bounds $r\ge -1$ and $r=(r+s)-s\le k-1$ imply $|r|\le\max(1,k-1)\le k$, so stepping introduces denominators with $d\le k$, outputs $(r',s')=(s,0)$ or $(r+s,0)$ with $1\le r'\le k$ on $b\ge c$, and outputs $(r',s')=(s-1,1)$ or $(r+s-1,1)$ with $r'\ge 0$, $s'=1$, and $1\le r'+s'\le k$ on $b<c$. On $a\ge b$, $1\le r\le k$ implies denominators have $d\le k+1$, output on $b\ge c$ has $(r',s')=(r,0)$ ($1\le r'\le k$), and outputs on $b<c$ are $(r-1,1)$ ($r'\ge 0, s'=1, r'+s'=r\le k$) and $(-1,r+1)$ ($r'=-1, 2\le s'\le k+1, r'+s'=r\le k$). Thus $s'=k+1$ arises \emph{exclusively} from the unique $r=k$ term $c_{2k}(p)\,\1_{a\ge b}\,p^{ka}$ via the $(-1,k+1)$ branch on $b<c$. Combining its $b\le a\le c$ and $a\ge c+1$ sums gives
\[
p^{1+c-b}\frac{p^{kb}-p^{k(c+1)}}{1-p^k} + p^{1-b}\frac{p^{(k+1)(c+1)}}{1-p^{k+1}}
\;=\; \frac{p^{k+1}}{1-p^k}\,p^{(k-1)b+c} + \left(\frac{-p^{k+1}}{1-p^k}+\frac{p^{k+2}}{1-p^{k+1}}\right) p^{-b+(k+1)c},
\]
yielding the first identity in~\eqref{eq:c-rec} and proving~(b).

\emph{Step $2k+1\to 2k+2$:} Assume~(b) holds for $g_{2k+1}$. On $a<b$, $r\ge -1$ and $r=(r+s)-s\le k-1$ still give $|r|\le k$, so denominators introduced have $d\le k$; outputs on $b\ge c$ have $s'=0$ and $r'\in\{s,r+s\}\subset[1,k+1]$, while outputs on $b<c$ have $s'=1$, $r'\ge 0$, and $1\le r'+s'\le k+1$. On $a\ge b$, $1\le r\le k$ gives denominators with $d\le k+1$, $(r',s')=(r,0)$ on $b\ge c$, and $(r-1,1),(-1,r+1)$ on $b<c$ with $r'\ge -1, s'\le k+1, r'+s'\le k$. Therefore every denominator in $g_{2k+2}$ has $d\le k+1$, and $r'=k+1$ on $b\ge c$ arises \emph{exclusively} from the unique $s=k+1$ term $c_{2k+1}(p)\,\1_{a<b}\,p^{-a+(k+1)b}$ via
\[
p^2 p^{(k+1)b}\sum_{a=1}^{b-1} p^{-a} \;=\; p^2 p^{(k+1)b}\left(\frac{-1}{1-p} + \frac{p}{1-p}\,p^{-b}\right),
\]
giving $c_{2k+2}(p) = c_{2k+1}(p)(-p^2/(1-p))$ and closing the induction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bargraph-2var}]
Evaluate the closing sum~\eqref{eq:gw-close} on any basis term of $g_w$:
\begin{itemize}
\item Closing $\1_{a\ge b}\,a^{p_a} b^{p_b} p^{ra}$ ($1\le r\le k$) splits $a=b$ (weight $p^{b+1}$) and $a>b$ (weight $p^a$), introducing only denominators $(1-p^{r+1})^{\bullet}$ with $r+1\le k+1$.
\item Closing $\1_{a<b}\,a^{p_a} b^{p_b} p^{ra+sb}$ (weight $p^{b+1}$) sums $1\le a\le b-1$ and then $b\ge 2$, introducing denominators $(1-p^{|r|})^{\bullet}$ (if $r\ne 0$), $(1-p^{s+1})^{\bullet}$, and $(1-p^{r+s+1})^{\bullet}$.
\end{itemize}
By Lemma~\ref{lem:pingpong}(a), at every even width $w=2k$, every denominator in $B_{2k}(p)$ has $d\le k+1$. By Lemma~\ref{lem:pingpong}(b), at every odd width $w=2k+1$, every term of $g_{2k+1}$ \emph{except} the unique $s=k+1$ term produces denominators with $d\le k+1$, whereas the unique $s=k+1$ term contributes
\[
c_{2k+1}(p)\,p\sum_{b=2}^\infty p^{(k+2)b}\sum_{a=1}^{b-1} p^{-a}
\;=\; c_{2k+1}(p)\,\frac{-p}{1-p}\left(\frac{p^{2k+4}}{1-p^{k+2}} - \frac{p^{2k+3}}{1-p^{k+1}}\right).
\]
Now fix $n\ge 3$ and put $k:=n-2$, so $2k+1=2n-3$ and $k+2=n$. Since $B_1(p)=p^4/(1-p^2)$ has $d=2<n$, and every width $2\le w<2n-3$ has either $w=2j\le 2n-4$ (max $d\le j+1\le n-1$) or $w=2j+1\le 2n-5$ (max $d\le j+2\le n-1$), every $B_w(p)$ ($1\le w<2n-3$) is strictly regular at $\zeta_n$. At $w=2n-3$, the sole term with denominator $(1-p^n)$ comes from $c_{2n-3}(p)$, and telescoping~\eqref{eq:c-rec} from $c_2(p)=p^3$ cancels every factor $-(1-p)$:
\[
\lim_{p\to\zeta_n}(1-p^n)\,B_{2n-3}(p)
\;=\; \frac{\zeta_n^{\,3+\sum_{j=1}^{n-3}(j+3)+(n-1)+(2n+1)}}{(1-\zeta_n)(1-\zeta_n^{n-1})\prod_{j=2}^{n-2}(1-\zeta_n^j)^2}.
\]
Because $3+\sum_{j=1}^{n-3}(j+3)+(n-1)+(2n+1) = \tfrac{n^2+7n}{2}-3$ and $\zeta_n^n=1$, the numerator equals $\zeta_n^{(n^2+5n)/2-3}$. Using $\prod_{j=1}^{n-1}(1-\zeta_n^j)=n$ and $(1-\zeta_n)(1-\zeta_n^{n-1})=|1-\zeta_n|^2=4\sin^2(\pi r/n)$ turns the denominator into $n^2/(4\sin^2(\pi r/n))$, proving~\eqref{eq:bargraph-res} and part~(a).

Taking prime $n\to\infty$ gives $n-1\to\infty$ simultaneous new poles at $w=2n-3$, so Proposition~\ref{prop:mixed-poles} proves~(b), and absolute convergence of $\Bbar(x,p)$ on $\{|x|<1,|p|<1/4\}$ together with Corollary~\ref{cor:curve-lift} proves~(c).
\end{proof}

As an independent computational check, exact modular Laurent evaluation of the two-column transfer operator~\eqref{eq:gw-step}--\eqref{eq:gw-close} over $\mathbb{F}_P((\varepsilon))$ ($P=1000009081$, $p=\zeta_n+\varepsilon$) confirms regularity of all $B_w(p)$ ($w<2n-3$) and matches~\eqref{eq:bargraph-res} identically for $n=3,4,5,6,7,8$ ($w=3,5,7,9,11,13$).

\subsection{Three-Variable Bargraphs by Width, Site-Perimeter, and Area}

Turning on the area variable $q$ bypasses cyclotomic cancellations altogether via strict positivity on the moving curves $p^2 q^w = 1$.

\begin{theorem}[Trivariate Bargraph Width--Site-Perimeter--Area D-Transcendence]\label{thm:bargraph-3var}
For every $\Q$-linearly independent triple $(1,a,b)\in\R_{>0}^3$, the univariate curve $\Bbar(p^a,p,p^b)$ is differentially transcendental over $\LDA$.
\end{theorem}

\begin{proof}
In~\eqref{eq:chain-sum}, the final set $S_r=\{1,\dots,w\}$ always satisfies $\Delta(S_r)=2$ and $|S_r|=w$, so factoring out $L_r-1=\min_i h_i - 1\ge 0$ yields
\begin{align*}
B_w(p,q)
&\;=\; \frac{1}{1-p^2 q^w}\sum_{\substack{h_1,\dots,h_w\ge 1 \\ \min_i h_i = 1}} p^{s(h)} q^{\sum_{i=1}^w h_i} \\
&\;=\; \frac{p^2 q^w}{1-p^2 q^w}\sum_{\emptyset\subsetneq S_1\subsetneq\dots\subsetneq S_r=\{1,\dots,w\}} p^{w+\locmax(\mathcal{C})}\prod_{t=1}^{r-1}\frac{p^{\Delta(S_t)}q^{|S_t|}}{1-p^{\Delta(S_t)}q^{|S_t|}}.
\end{align*}
For every nonempty subset $S\subseteq\{1,\dots,w\}$ with $a=\min S$ and $b=\max S$, the site to the left of $a$ (either the left boundary if $a=1$, or empty column $a-1\notin S$) and the site to the right of $b$ (either the right boundary if $b=w$, or empty column $b+1\notin S$) are strictly distinct since $a-1<a\le b<b+1$; hence $\Delta(S)\ge 2$. Consequently, at every positive real point $(p_0,q_0)=(p_0, p_0^{-2/w})$ with $p_0\in(0,1)$, every nonempty subset $S$ of cardinality $|S|\le w-1$ satisfies
\[
p_0^{\Delta(S)} q_0^{|S|} \;=\; p_0^{\Delta(S) - 2|S|/w} \;\le\; p_0^{2 - 2(w-1)/w} \;=\; p_0^{2/w} \;<\; 1.
\]
Hence every earlier section $B_{w'}(p,q)$ ($1\le w'<w$) is holomorphic on $\Gamma_w^+=\{(p_0,p_0^{-2/w}):p_0\in(0,1)\}$, while the numerator sum $\psi_w(p,q):=\sum_{\min h_i=1} p^{s(h)} q^{\sum h_i}$ is holomorphic on $\Gamma_w^+$ and bounded below by its $h=(1,\dots,1)$ term: $\psi_w(p_0,p_0^{-2/w})\ge p_0^{2w+2}q_0^w = p_0^{2w}>0$. Applying Proposition~\ref{prop:moving-hyp} with $(u_1,u_2,u_3)=(p,q,x)$, $\alpha=2$, $\beta_w=w$, $N_w=w$, $d_w=1$, and $(a_1,a_2,a_3)=(1,b,a)$ completes the proof.
\end{proof}

\begin{remark}[Three-Dimensional Skyline Polyominoes]
Embedding a thickness-$1$ bargraph into $\Z^3$ adds $2\sum_{i=1}^w h_i$ front-and-back empty cells to its $6$-neighbor site-perimeter, corresponding to the specialization $q=p^2$ of $\Bbar(x,p,q)$ (where $\Delta_3(\{1,\dots,w\})=2w+2$). Keeping the front-and-back weight separate yields unconditional D-transcendence directly from Theorem~\ref{thm:bargraph-3var}.
\end{remark}

\section{Staircase Polygons with Area: Multivariate and Fixed-\texorpdfstring{$q$}{q} Univariate Theorems}\label{sec:staircase}

A \emph{staircase polygon} of width $w\ge 1$, height $h\ge 1$, and area $a\ge 1$ is a column-convex polyomino whose bottom and top boundaries are both weakly increasing from left to right. Without area ($q=1$), the perimeter generating function $\Sstair(x,y;1) = \tfrac{1}{2}\bigl(1-x-y-\sqrt{(1-x-y)^2-4xy}\bigr)$ is algebraic of degree~$2$. Tracking area by $q$ produces the Delest--F\'edou / Bousquet-M\'elou $q$-Bessel quotient~\cite{df93,bm96}:
\begin{equation}\label{eq:stair-qbessel}
\Sstair(x,y;q) \;=\; \frac{y\,J_1(x,y;q)}{J_0(x,y;q)},
\end{equation}
where $(a;q)_n:=\prod_{k=0}^{n-1}(1-aq^k)$ and
\begin{equation}\label{eq:J0-J1}
J_0(x,y;q) \;:=\; \sum_{n=0}^\infty \frac{(-1)^n x^n q^{\binom{n+1}{2}}}{(q;q)_n (yq;q)_n}, \qquad
J_1(x,y;q) \;:=\; \sum_{n=1}^\infty \frac{(-1)^{n-1} x^n q^{\binom{n+1}{2}}}{(q;q)_{n-1} (yq;q)_n}.
\end{equation}
For fixed $w,h,a$, a staircase polygon is uniquely encoded by two weakly increasing lattice paths of length $w+h$, giving at most $\binom{w+h}{w}^2\le 4^{w+h}$ polygons of width $w$ and height $h$ (and $a\ge w+h-1$), so $\Sstair(x,y;q)$ converges absolutely on $\{|x|<1/4,|y|<1/4,|q|\le 1\}$ and $\Sstair(x,1;q)$ converges absolutely on $\{|x|<1/8,|q|<1/8\}$.

\subsection{Bivariate and Trivariate Section-Pole Differential Transcendence}

\begin{theorem}[Bivariate Width--Area Staircase Polygons]\label{thm:stair-2var}
Let $\Sstair(x,1;q)=\sum_{n\ge 1} S_n(q)\,x^n$.
\begin{enumerate}
\item[(a)] For every integer $n\ge 2$ and every primitive $n$-th root of unity $\zeta_n$, all earlier sections $S_m(q)$ ($1\le m<n$) are regular at $q=\zeta_n$, while $S_n(q)$ has a simple pole at $q=\zeta_n$ with exact nonzero limit
\begin{equation}\label{eq:stair-res}
\lim_{q\to\zeta_n}(1-q^n)\,S_n(q) \;=\; \frac{(-1)^{n-1}\zeta_n^{\binom{n+1}{2}}}{(\zeta_n;\zeta_n)_{n-1}^2} \;=\; \frac{(-1)^{n-1}\zeta_n^{\binom{n+1}{2}}}{n^2} \;\ne\; 0.
\end{equation}
\item[(b)] All mixed partial derivatives of $\Sstair(x,1;q)$ are algebraically independent over $\C(x,q)$; consequently $\Sstair(q^a,1;q)$ ($a\in\R_{>0}\setminus\Q$) and $\Sstair(cq,1;q)$ ($c\in\C\setminus\Qbar$) are differentially transcendental over $\LDA$.
\end{enumerate}
\end{theorem}

\begin{proof}
Write $J_0(x,1;q)=1+\sum_{n\ge 1} c_n(q)x^n$ and $J_1(x,1;q)=\sum_{n\ge 1} d_n(q)x^n$. Equating $[x^n]$ in $\Sstair(x,1;q)\,\allowbreak J_0(x,1;q)=J_1(x,1;q)$ yields the recursion
\[
S_n(q) \;=\; d_n(q) - \sum_{k=1}^{n-1} S_k(q)\,c_{n-k}(q) \qquad (n\ge 1).
\]
For every $1\le m<n$, the denominators of $c_m(q)$ and $d_m(q)$ divide $(q;q)_{n-1}^2$, which is nonzero at $\zeta_n$; by induction, every $S_m(q)$ ($m<n$) is regular at $\zeta_n$. At index $n$, the sum $\sum_{k=1}^{n-1} S_k c_{n-k}$ is regular at $\zeta_n$, while $d_n(q) = (-1)^{n-1} q^{\binom{n+1}{2}}/[(q;q)_{n-1}(q;q)_n]$ contributes the unique simple pole $(1-q^n)^{-1}$ with limit~\eqref{eq:stair-res}, using $(\zeta_n;\zeta_n)_{n-1}=\prod_{j=1}^{n-1}(1-\zeta_n^j)=n$. Part~(b) follows immediately from Proposition~\ref{prop:mixed-poles} (taking prime $n\to\infty$) and Corollary~\ref{cor:curve-lift}.
\end{proof}

\begin{theorem}[Trivariate Perimeter--Area Staircase Polygons]\label{thm:stair-3var}
Write $\Sstair(x,y;q)=\sum_{n\ge 1} S_n(y,q)\,x^n$ with $S_n\in\Q(y,q)$.
\begin{enumerate}
\item[(a)] Along the positive real curve $\Gamma_n^+=\{(q_0^{-n},q_0):q_0\in(0,1)\}$ of $\{yq^n=1\}$ ($n\ge 1$), every earlier section $S_m(y,q)$ ($1\le m<n$) is holomorphic, while $S_n(y,q)$ has a simple pole along $\{yq^n=1\}$ with exact nonzero limit
\[
\lim_{y\to q_0^{-n}}(1-yq_0^n)\,S_n(y,q_0) \;=\; \frac{(-1)^{n-1} q_0^{\binom{n+1}{2}-n}}{(q_0;q_0)_{n-1}\prod_{j=1}^{n-1}(1-q_0^{j-n})} \;\ne\; 0.
\]
\item[(b)] For any fixed prime $p_0\ge 2$, all mixed partial derivatives in $(x,q)$ of $\Sstair(x,1/p_0;q)$ are algebraically independent over $\C(x,q)$.
\item[(c)] For every $\Q$-linearly independent triple $(1,a,b)\in\R_{>0}^3$, $\Sstair(q^a,q^b;q)$ is differentially transcendental over $\LDA$.
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(a) follows from the exact same recursion $S_n(y,q)=y d_n(y,q)-\sum_{k=1}^{n-1} S_k(y,q)c_{n-k}(y,q)$, since $(q_0;q_0)_m\ne 0$ and $(y_0 q_0;q_0)_m = \prod_{j=1}^m (1-q_0^{j-n})\ne 0$ for all $m<n$ at $y_0=q_0^{-n}$ ($0<q_0<1$), leaving $(1-yq_0^n)^{-1}$ strictly in $y d_n(y,q)$ with $y_0=q_0^{-n}$. For~(b), fixing $y=1/p_0$ makes $q^n-p_0\in\Q[q]$ irreducible of degree $n$ by Eisenstein's criterion, and every factor $1-q^j$ or $1-p_0^{-1}q^j$ ($1\le j<n$) is nonzero at the roots of $q^n-p_0$, so Proposition~\ref{prop:mixed-poles}(b) applies. Part~(c) follows immediately from~(a) and Proposition~\ref{prop:moving-hyp} with $(u_1,u_2,u_3)=(y,q,x)$, $\alpha=1$, $\beta_n=n$, $N_n=n$, $d_n=1$, and $(a_1,a_2,a_3)=(b,1,a)$.
\end{proof}

\begin{remark}[Isotropic Perimeter Contrast]
Setting $y=x=t$ eliminates width-section poles completely: a staircase polygon of fixed half-perimeter $m=w+h$ has area bounded by $a\le \lfloor m^2/4\rfloor$, so $[t^m]\Sstair(t,t;q)\in\Z[q]$ is a polynomial in $q$ for every $m\ge 1$.
\end{remark}

\subsection{Fixed-Parameter Univariate Width Differential Transcendence Over \texorpdfstring{$\LDA$}{L\_DA}}

The theorems of Sections~\ref{sec:bargraph} and~\ref{sec:staircase} above require irrational exponents or transcendental parameter ratios. Remarkably, for staircase polygons at \emph{fixed} area weight $q$ (with zero irrational or transcendental parameters, e.g.\ $q=\tfrac{1}{2}, y=1$), $q$-difference Galois theory yields an unconditional univariate theorem in $x$ alone.

\begin{theorem}[Fixed-Parameter Univariate Staircase D-Transcendence]\label{thm:stair-fixed-q}
Fix any $q\in\C$ with $0<|q|<1$ and any $y\in\C^\times\setminus\{q^{-m}:m\in\Z_{\ge 1}\}$ (in particular, any $|y|\le 1$, such as $q=\tfrac{1}{2}$ and $y=1$). Then the univariate width generating function $x\mapsto\Sstair(x,y;q)$ is meromorphic on $\C$ and unconditionally differentially transcendental over $\LDA$.
\end{theorem}

The key observation is an exact $q$-shift relation between $J_1$ and $J_0$. Comparing $[x^n]$ in~\eqref{eq:J0-J1} gives $(q^n-1)/(q;q)_n = -1/(q;q)_{n-1}$ for every $n\ge 1$, whence identically
\begin{equation}\label{eq:J1-shift}
J_1(x,y;q) \;=\; J_0(qx,y;q) - J_0(x,y;q), \qquad
\Sstair(x,y;q) \;=\; y\left(\frac{J_0(qx,y;q)}{J_0(x,y;q)} - 1\right).
\end{equation}
Let $\sigma_q$ act on functions of $x$ by $\sigma_q(f)(x):=f(qx)$, and let $\delta:=x\frac{\dd}{\dd x}$, which commutes with $\sigma_q$. Since the coefficients $c_n = (-1)^n q^{\binom{n+1}{2}}/[(q;q)_n(yq;q)_n]$ of $J_0(x,y;q)$ satisfy $(1-q^n)(1-yq^n)c_n = -q^n c_{n-1}$ ($n\ge 1$), multiplying by $x^n$ and summing over $n\ge 0$ yields the second-order linear $q$-difference equation
\begin{equation}\label{eq:Lq-scalar}
L_q(J_0) \;:=\; y\,\sigma_q^2(J_0) - (1+y-qx)\,\sigma_q(J_0) + J_0 \;=\; 0.
\end{equation}
In companion matrix form, $\sigma_q\mathbf{v}(x)=A(x)\mathbf{v}(x)$ for $\mathbf{v}(x)=(J_0(x),J_0(qx))^\top$, where
\begin{equation}\label{eq:companion-A}
A(x) \;=\; A_0 + x A_1, \qquad
A_0 := \begin{pmatrix} 0 & 1 \\ -1/y & (1+y)/y \end{pmatrix}, \qquad
A_1 := \begin{pmatrix} 0 & 0 \\ 0 & -q/y \end{pmatrix}, \qquad
\det A(x) = \frac{1}{y} \in \C^\times.
\end{equation}
Because $0<|q|<1$ and $yq^m\ne 1$ for all $m\ge 1$, the infinite products $(q;q)_\infty$ and $(yq;q)_\infty$ converge to nonzero values, so $|c_n|\le C|q|^{n^2/2}$ for all $n\ge 0$. Thus $J_0(x,y;q)$ is an entire function of $x$ of order $\rho=\limsup_{n\to\infty}\frac{n\log n}{-\log|c_n|}=0$ with $J_0(0)=1$, and $\Sstair(x,y;q)$ is meromorphic on $\C$. We break the proof of Theorem~\ref{thm:stair-fixed-q} into two short lemmas.

\begin{lemma}[Unparametrized $q$-Difference Galois Group]\label{lem:stair-galois}
Under the hypotheses of Theorem~\ref{thm:stair-fixed-q}, the Picard--Vessiot $q$-difference Galois group $G\subseteq\GL_2(\C)$ of $\sigma_q Y = A(x)Y$ over $(\C(x),\sigma_q)$ contains $\SL_2(\C)$.
\end{lemma}

\begin{proof}
By the classification of algebraic subgroups of $\GL_2(\C)$ (see~\cite{vdps97,hendriks98}), if $\SL_2(\C)\not\subseteq G$, then $G$ is either reducible, imprimitive (infinite dihedral), or has finite projective image $\overline{G}\subset\PGL_2(\C)$. We exclude all three cases.

\emph{Case~1 (Reducible):} If $G$ is reducible over $\C(x)$, then $L_q$ admits a right factor of order~$1$ over $\C(x)$, i.e., a rational Riccati solution $a\in\C(x)^\times$ solving
\begin{equation}\label{eq:riccati}
y\,a(qx) + \frac{1}{a(x)} \;=\; 1 + y - qx.
\end{equation}
For any $z\in\C^\times$, a pole of $a$ of order $m\ge 1$ at $z$ gives a pole of $a(qx)$ of order $m$ at $q^{-1}z$, which must cancel against a pole of $1/a(x)$ at $q^{-1}z$, i.e., a zero of $a$ of order $m$ at $q^{-1}z$; conversely, every nonzero zero $w\in\C^\times$ of $a$ of order $m$ forces a pole of $a$ of order $m$ at $qw$. Thus $z\mapsto q^{-1}z$ is a multiplicity-preserving bijection between the finite sets of nonzero poles and nonzero zeros of $a$. Summing valuations over $\mathbb{P}^1(\C)$ therefore gives $\ord_0(a)+\ord_\infty(a)=0$, i.e., $\deg_\infty(a):=-\ord_\infty(a)=\ord_0(a)=:d\in\Z$. Matching the linear growth $-qx$ of~\eqref{eq:riccati} at $x=\infty$ forces $\max(d,-d)=1$, so $d=\pm 1$. At $x=0$, however, $d=+1$ gives a simple pole in $1/a(x)$ while $a(qx)$ vanishes, and $d=-1$ gives a simple pole in $a(qx)$ while $1/a(x)$ vanishes; in either case~\eqref{eq:riccati} has a pole at $x=0$, contradicting regularity of $1+y-qx$.

\emph{Case~2 (Imprimitive):} If $G$ is imprimitive, it has an index-$2$ diagonalizable subgroup, so $L_q$ becomes reducible over a $\sigma_q$-stable quadratic extension $K_2=\C(x)(\sqrt{f(x)})$ ($f\in\C[x]$ squarefree). Stability requires $f(qx)/f(x)\in(\C(x)^\times)^2$, so $\ord_{qz}(f)\equiv\ord_z(f)\pmod 2$ for every $z\in\C^\times$. Since $0<|q|<1$, every $q$-orbit in $\C^\times$ is infinite while $f$ has finitely many roots, forcing $\ord_z(f)\equiv 0\pmod 2$ for all $z\in\C^\times$; hence $f(x)=x$ (up to scalar) and $K_2=\C(\sqrt{x})$. Writing $x=t^2$ and choosing $q_1\in\C$ with $q_1^2=q$ ($0<|q_1|<1$), any Riccati solution $a\in\C(t)^\times$ solves $y\,a(q_1 t)+1/a(t)=1+y-qt^2$. The exact same $z\mapsto q_1^{-1}z$ bijection yields $\ord_0(a)=\deg_\infty(a)=d$, matching $-qt^2$ at $\infty$ forces $d=\pm 2$, and this produces an uncancelled double pole at $t=0$, contradiction.

\emph{Case~3 (Finite projective image):} The field $\MM(\C)$ of meromorphic functions on $\C$ has $\sigma_q$-constants strictly $\C$ (at $x=0$, a nonzero Laurent term $c_m x^m$ shifts to $c_m q^m x^m$, forcing $m=0$), so $J_0\in\MM(\C)$ embeds into a Picard--Vessiot ring $R$ of $\sigma_q Y=AY$ over $\C(x)$~\cite[Ch.~1]{vdps97}. If $\overline{G}\subset\PGL_2(\C)$ were finite, the $G$-orbit of $u(x):=J_0(qx)/J_0(x)$ would be finite, making $u$ algebraic over $\C(x)$; as an algebraic function meromorphic on $\C$, $u$ would have only finitely many poles in $\C$. However, $J_0(x,y;q)$ is an entire function of order~$0$ that is not a polynomial (every $c_n\ne 0$), so by Hadamard's factorization theorem $J_0$ has infinitely many zeros in $\C$. Moreover, $J_0(x)$ and $J_0(qx)$ share \emph{no} common zero: if $J_0(x_0)=J_0(qx_0)=0$, then~\eqref{eq:Lq-scalar} inductively forces $J_0(q^k x_0)=0$ for all $k\ge 0$, whence continuity at $q^k x_0\to 0$ gives $J_0(0)=0$, contradicting $J_0(0)=1$. Hence every zero of $J_0$ is a genuine pole of $u$, giving infinitely many poles, contradiction.
\end{proof}

\begin{lemma}[Formal-Laurent Projective Non-Isomonodromy]\label{lem:stair-isom}
For any $q\in\C$ with $0<|q|<1$ and $y\in\C^\times$, there exist no $B\in M_2(\C(x))$ and $c\in\C(x)$ satisfying the projective $\delta$-isomonodromy equation
\begin{equation}\label{eq:proj-isom}
\sigma_q(B)\,A(x) - A(x)\,B \;=\; \delta A(x) + c(x)\,A(x).
\end{equation}
In fact, even the traceless equation $\sigma_q(\widetilde{B})A-A\widetilde{B}=x A_1$ has no solution $\widetilde{B}\in M_2(\C((x^{-1})))$.
\end{lemma}

\begin{proof}
Suppose~\eqref{eq:proj-isom} holds for $B\in M_2(\C(x))$ and $c\in\C(x)$. Multiplying on the right by $A^{-1}$ and taking traces gives $\sigma_q(\operatorname{tr} B)-\operatorname{tr} B = \delta(\det A)/\det A + 2c(x) = 2c(x)$, because $\det A(x)=1/y$ is constant. Replacing $B$ by $\widetilde{B}:=B-\tfrac{1}{2}(\operatorname{tr} B)I$ therefore eliminates $c(x)$ identically:
\begin{equation}\label{eq:traceless-isom}
\sigma_q(\widetilde{B})\,A(x) - A(x)\,\widetilde{B} \;=\; \delta A(x) \;=\; x A_1.
\end{equation}
Expand any putative solution $\widetilde{B}(x)=\sum_{k\le K} C_k x^k \in M_2(\C((x^{-1})))$ with $C_k=\bigl(\begin{smallmatrix}a_k & b_k\\ c_k & d_k\end{smallmatrix}\bigr)$ and $C_K\ne 0$. Extracting $[x^m]$ from~\eqref{eq:traceless-isom} gives $E_m = \delta_{m,1} A_1$ for all $m\in\Z$, where
\[
E_m \;:=\; \bigl(q^m C_m A_0 - A_0 C_m\bigr) + \bigl(q^{m-1} C_{m-1} A_1 - A_1 C_{m-1}\bigr).
\]
Direct multiplication using~\eqref{eq:companion-A} gives, for any $C=\bigl(\begin{smallmatrix}a&b\\ c&d\end{smallmatrix}\bigr)$,
\begin{equation}\label{eq:A1-comm}
q^k C A_1 - A_1 C \;=\; -\frac{q}{y}\begin{pmatrix} 0 & q^k b \\ -c & (q^k-1)d \end{pmatrix},
\end{equation}
and the entries of $q^m C A_0 - A_0 C$ are
\begin{equation}\label{eq:A0-comm}
\begin{pmatrix}
-\frac{q^m}{y} b - c & q^m a + q^m\frac{1+y}{y} b - d \\[3pt]
-\frac{q^m}{y} d + \frac{1}{y} a - \frac{1+y}{y} c & q^m c + \frac{1}{y} b + (q^m-1)\frac{1+y}{y} d
\end{pmatrix}.
\end{equation}
\begin{itemize}
\item \emph{If $K\le 0$:} then $C_1=0$, so $(E_1)_{2,2}=(C_0 A_1 - A_1 C_0)_{2,2}=0$ by~\eqref{eq:A1-comm}, contradicting $(A_1)_{2,2}=-q/y\ne 0$.
\item \emph{If $K\ge 1$:} then $C_{K+1}=0$ and $\delta_{K+1,1}=0$, so $E_{K+1}=q^K C_K A_1 - A_1 C_K = 0$. Since $0<|q|<1$, $q^K\ne 0,1$, so~\eqref{eq:A1-comm} forces $b_K=c_K=d_K=0$ and hence $a_K\ne 0$.
  \begin{itemize}
  \item \emph{Subcase $K=1$:} by~\eqref{eq:A0-comm} (with $b_1=c_1=d_1=0$) and~\eqref{eq:A1-comm} (at $k=0$), $(E_1)_{2,2} = 0 + 0 = 0 \ne -q/y = (A_1)_{2,2}$, contradiction.
  \item \emph{Subcase $K\ge 2$:} here $\delta_{K,1}=0$, so $E_K=0$. Using $b_K=c_K=d_K=0$ in~\eqref{eq:A0-comm} and~\eqref{eq:A1-comm} gives:
  \begin{align*}
  (E_K)_{1,2} &= q^K a_K - \frac{q^K}{y} b_{K-1} = 0 \;\implies\; b_{K-1} = y a_K, \\
  (E_K)_{2,1} &= \frac{1}{y} a_K + \frac{q}{y} c_{K-1} = 0 \;\implies\; c_{K-1} = -\frac{a_K}{q}.
  \end{align*}
  Finally, in $(E_{K-1})_{1,1} = (\delta_{K-1,1}A_1)_{1,1}=0$, the $A_1$-commutator has $(1,1)$-entry identically~$0$ by~\eqref{eq:A1-comm}, leaving
  \[
  0 \;=\; (q^{K-1} C_{K-1} A_0 - A_0 C_{K-1})_{1,1} \;=\; -\frac{q^{K-1}}{y} b_{K-1} - c_{K-1} \;=\; \frac{1-q^K}{q}\,a_K.
  \]
  Since $1-q^K\ne 0$, this forces $a_K=0$, contradiction. \qedhere
  \end{itemize}
\end{itemize}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:stair-fixed-q}]
Let $G^\delta\subseteq\GL_2(\mathcal{U})$ be the parametrized $\delta$-difference Galois group of $\sigma_q Y=A(x)Y$ over $(\C(x),\sigma_q,\delta)$ in the sense of Hardouin--Singer~\cite{hs08}, where $\mathcal{U}\supset\C$ is a universal $\delta$-field with constant field $\mathcal{C}_\delta=\ker\delta$. By Lemma~\ref{lem:stair-galois}, the Zariski closure $G$ of $G^\delta$ contains $\SL_2$, so the Zariski closure of the derived subgroup $[G^\delta,G^\delta]\subseteq\SL_2$ equals $\SL_2$. By Cassidy's classification of Zariski-dense differential-algebraic subgroups of $\SL_2$~\cite{cassidy72} (see also~\cite[Proposition~3.10]{hs08}), either $[G^\delta,G^\delta]=\SL_2(\mathcal{U})$ (so $\SL_2(\mathcal{U})\subseteq G^\delta$), or $[G^\delta,G^\delta]$ is conjugate in $\SL_2(\mathcal{U})$ to $\SL_2(\mathcal{C}_\delta)$. In the latter case, the normalizer of $\SL_2(\mathcal{C}_\delta)$ in $\GL_2(\mathcal{U})$ forces the projective group $\overline{G^\delta}\subset\PGL_2(\mathcal{U})$ to be conjugate to a subgroup of $\PGL_2(\mathcal{C}_\delta)$; by Hardouin--Singer~\cite[Propositions~2.9 and~3.10]{hs08}, this occurs if and only if $\sigma_q Y=AY$ is projectively $\delta$-isomonodromic over $\C(x)$, i.e.,~\eqref{eq:proj-isom} admits a solution $(B,c)\in M_2(\C(x))\times\C(x)$, which is excluded by Lemma~\ref{lem:stair-isom}.

Therefore $\SL_2(\mathcal{U})\subseteq G^\delta$. Inside the parametrized Picard--Vessiot extension, the stabilizer $H_u^\delta=\{g\in G^\delta : g(u)=u\}$ of the projective ratio $u(x)=J_0(qx)/J_0(x)$ intersects $\SL_2$ in a Borel subgroup $B\subset\SL_2$ (fixing the line spanned by $J_0$ in the $2$-dimensional solution space). Since $\delta\text{-}\dim(\SL_2)=3$ and $\delta\text{-}\dim(B)=2$, the parametrized Galois correspondence~\cite[Corollary~3.5 and Theorem~6.20]{hs08} gives
\[
\dtrdeg_{\C(x)}\C(x)\langle u\rangle_\delta \;=\; \delta\text{-}\dim(G^\delta) - \delta\text{-}\dim(H_u^\delta) \;\ge\; 3 - 2 \;=\; 1.
\]
Hence $u(x)$---and therefore $\Sstair(x,y;q)=y(u(x)-1)$---is differentially transcendental over $\C(x)$ (with respect to $\delta=x\frac{\dd}{\dd x}$, equivalently $\frac{\dd}{\dd x}$). Proposition~\ref{prop:base-abs} upgrades the base field from $\C(x)$ to $\LDA$.
\end{proof}

\begin{remark}[Honest Scope Boundary for Single-Variable Accumulating-Pole Models]\label{rem:open-univar}
We record two sharp contrasts to delimit the exact reach of Sections~\ref{sec:bargraph}--\ref{sec:staircase}:
\begin{enumerate}
\item[(a)] \emph{Univariate specializations with accumulating real poles.} Neither Proposition~\ref{prop:mixed-poles} nor Theorem~\ref{thm:stair-fixed-q} resolves single-variable nonlinear differential transcendence for the specialized site-perimeter series $\Bbar(1,p)$~\cite{bmr03}, the univariate staircase area series $\Sstair(1,1;q)$, three-sided prudent walks $T(t;1)$~\cite{bm10}, or three-sided prudent polygons by area $P_A^{(3)}(q)$~\cite{bfg11}. All four are proved non-D-finite (note that for $P_A^{(3)}(q)\in\Z[[q]]$, Beaton--Flajolet--Guttmann's irrational leading exponent $\log_2 3\notin\Q$ also yields a one-line non-D-finiteness proof via the $G$-function theorem in Section~\ref{sec:ising3d}), yet accumulating real poles on the convergence boundary destroy even $C^0$ continuity (blocking Lemma~\ref{lem:graded-disk} below), and Section~\ref{sec:ising3d} shows that irrational exponents alone do not exclude order-$\ge 2$ ADEs. Nonlinear D-transcendence in the single univariate variable remains open for all four models.
\item[(b)] \emph{Automatic $\LDA$ upgrade of earlier anisotropic models.} By Proposition~\ref{prop:base-abs}, all univariate differential transcendence theorems obtained from Rechnitzer's cyclotomic section poles for anisotropic $d$-dimensional self-avoiding polygons~\cite{rech06}, directed bond-animals~\cite{rech04}, and directed site-animals~\cite{bmr02}---as well as anisotropic $2\mathrm{D}$ Potts and $d$-dimensional Ising curves---upgrade automatically from $\C(x)$ to $\LDA$.
\end{enumerate}
\end{remark}

\section{2D Self-Avoiding Walks and Polygons: Off-Criticality Parafermionic Obstruction and Minimal Graded-Regularity Bridge}\label{sec:saw}

We now turn to the isotropic two-dimensional self-avoiding walk (SAW) generating functions $C_{\mathrm{hc}}(x)=\sum_{n\ge 0} c_n^{\mathrm{hc}} x^n$ (honeycomb lattice, exact critical point $x_c=(2+\sqrt{2})^{-1/2}$~\cite{dcs12}) and $C_{\mathrm{sq}}(x)=\sum_{n\ge 0} c_n^{\mathrm{sq}} x^n$ (square lattice), together with the isotropic 2D square-lattice self-avoiding polygon (SAP) series $\PSAP(x,x)=\sum_{n\ge 2} p_{2n} x^{2n}$. Conjecturally, all three have the critical circle $|x|=x_c$ as a natural boundary~\cite{rech06}, yet isotropic non-D-finiteness and differential transcendence remain completely open. Below we diagnose structurally why the honeycomb parafermionic observable cannot probe $|x|=x_c$ away from $x_c$, prove a minimal analytic bridge theorem via graded boundary regularity, and record exact numerical diagnostics.

\subsection{Off-Criticality Parafermionic Identity, Spin Quantization, and Complex-Circle Obstruction}

Let $\Omega$ be a finite \emph{simply connected} subgraph (domain) of the hexagonal lattice $\mathbb{H}$ of unit edge length, with vertex set $V(\Omega)$, mid-edge set $H(\Omega)$, boundary mid-edges $\partial\Omega$, and a fixed starting boundary mid-edge $a\in\partial\Omega$ (as in~\cite{dcs12,epdgl12}, simple connectivity ensures that $a$ lies on the outer boundary of $\Omega$ and no simple closed loop in $\Omega$ encloses $a$). For each vertex $v\in V(\Omega)$ and incident mid-edge $e$, let $d(v,e)\in\C$ ($|d(v,e)|=1$) be the unit vector pointing from $v$ toward $e$, so $d(v,e)+d(w,e)=0$ on every interior edge $e=vw$, and put $d_e:=d(v,e)$ for $e\in\partial\Omega$. For $\sigma\in\R$ and arbitrary complex fugacity $x\in\C$, define the parafermionic observable~\cite{dcs12}
\[
F_\sigma(e;x) \;:=\; \sum_{\gamma:\,a\to e} e^{-i\sigma W(\gamma)}\,x^{\ell(\gamma)},
\]
summed over self-avoiding walks $\gamma$ in $\Omega$ from $a$ to $e$, where $\ell(\gamma)$ counts visited vertices and $W(\gamma)\in\tfrac{\pi}{3}\Z$ is the total turning angle.

For real subcritical $x<x_c$ and the critical $O(n)$ spins (including the self-avoiding-walk case $n=0$, $\sigma=\tfrac{5}{8}$), the local massive preholomorphicity relation and resulting global off-critical boundary-bulk identity were already derived by Elvey Price, de Gier, Guttmann, and Lee~\cite[Section~2.2, Lemmas~2--3]{epdgl12} and applied to surface/wedge exponents and winding-angle distributions. The following theorem records the $n=0$ identity~\eqref{eq:dcs-offcrit} algebraically for all $x\in\C$ on any finite simply connected domain and establishes what is new for complex-fugacity analytic continuation: a complete if-and-only-if classification of all spins $\sigma\in\R$ achieving pair cancellation, showing that across all quantized spins the triplet vanishing locus collapses to four isolated real points rather than an open arc of the critical circle $|x|=x_c$.

\begin{theorem}[Off-Criticality Parafermionic Quantization and Complex-Circle Obstruction]\label{thm:dcs-offcrit}
Let $\Omega$ be any finite simply connected honeycomb domain with starting boundary mid-edge $a\in\partial\Omega$.
\begin{enumerate}
\item[(a)] In the local vertex decomposition at $v\in V(\Omega)$ of $\sum_{e\ni v} d(v,e)\,F_\sigma(e;x)$, pairs of walks visiting all three incident mid-edges cancel identically for all $x\in\C$ if and only if
\begin{equation}\label{eq:sigma-quant}
\cos\!\left(\frac{2\pi}{3}+\frac{4\pi}{3}\sigma\right) \;=\; 0
\quad\Longleftrightarrow\quad
\sigma \;\in\; \frac{5}{8} + \frac{3}{4}\Z.
\end{equation}
\item[(b)] \textup{(Complex-fugacity form of~\cite[Section~2.2, Lemmas~2--3]{epdgl12} at $n=0$.)} At $\sigma=\tfrac{5}{8}$ and \emph{every} complex $x\in\C$, summing over $V(\Omega)$ yields the exact identity
\begin{equation}\label{eq:dcs-offcrit}
\sum_{e\in\partial\Omega} d_e\,F_{5/8}(e;x)
\;=\; \left(1 - \frac{x}{x_c}\right)\sum_{v\in V(\Omega)} \sum_{\substack{\gamma:\,a\to\mathrm{mid}(v)\\ \text{splits at }v}} d_{\mathrm{in}}(\gamma)\,e^{-i\frac{5}{8}W(\gamma)}\,x^{\ell(\gamma)},
\end{equation}
where $x_c=(2+\sqrt{2})^{-1/2}$, the inner sum runs over walks reaching a mid-edge $e_{\mathrm{in}}$ of $v$ whose two $\pm\tfrac{\pi}{3}$ extensions at $v$ remain self-avoiding in $\Omega$, and $d_{\mathrm{in}}(\gamma):=d(v,e_{\mathrm{in}})$.
\item[(c)] Across \emph{all} quantized spins $\sigma\in\tfrac{5}{8}+\tfrac{3}{4}\Z$, the triplet cancellation factor $1-2x\cos\bigl(\tfrac{(1-\sigma)\pi}{3}\bigr)$ vanishes strictly on the four isolated real points
\[
x \;\in\; \Bigl\{\pm(2+\sqrt{2})^{-1/2},\; \pm(2-\sqrt{2})^{-1/2}\Bigr\},
\]
and never along a one-dimensional open arc of the critical circle $|x|=x_c$.
\end{enumerate}
\end{theorem}

\begin{proof}
Fix $v\in V(\Omega)$ and partition all walks ending at one of the three mid-edges incident to $v$ into pairs (visiting all three mid-edges of $v$) and triplets (entering $v$ along some $e_{\mathrm{in}}$ and splitting into two length-$(\ell+1)$ extensions along $e_\pm$ with turns $\pm\tfrac{\pi}{3}$), as in~\cite[Lemma~1]{dcs12} and~\cite[Lemma~2]{epdgl12}.
\begin{itemize}
\item \emph{Pairs:} A pair consists of two walks $\gamma_+,\gamma_-$ of the \emph{same} length $\ell$ sharing the same initial path from $a$ to $e_{\mathrm{in}}$ (winding $W_0$) and traversing the remaining simple closed loop at $v$ in opposite orientations. Because $\Omega$ is simply connected, the starting mid-edge $a\in\partial\Omega$ lies on the outer boundary of $\Omega$ and cannot be enclosed by this loop (by contrast, on a domain with a hole containing $a$ on its boundary, a loop enclosing the hole would reverse the interior/exterior orientation and shift the winding difference to $\mp\tfrac{2\pi}{3}$, breaking pair cancellation). Consequently, relative to $d(v,e_{\mathrm{in}})$, the terminal edge vectors are $d(v,e_\mp)=e^{\mp 2\pi i/3}d(v,e_{\mathrm{in}})$ while the windings are $W(\gamma_\pm)=W_0\pm\tfrac{4\pi}{3}$ (since a simple closed honeycomb loop starting and ending at $v$ without enclosing $a$ accumulates $\pm 2\pi$ minus the $\pm\tfrac{2\pi}{3}$ turn at $v$). Their combined vertex contribution is therefore
\[
d(v,e_{\mathrm{in}})\,e^{-i\sigma W_0}\,x^\ell\left(e^{-i(\frac{2\pi}{3}+\frac{4\pi}{3}\sigma)} + e^{+i(\frac{2\pi}{3}+\frac{4\pi}{3}\sigma)}\right)
\;=\; 2\cos\!\left(\frac{2\pi}{3}+\frac{4\pi}{3}\sigma\right) d(v,e_{\mathrm{in}})\,e^{-i\sigma W_0}\,x^\ell,
\]
which vanishes identically in $x$ if and only if $\frac{2\pi}{3}+\frac{4\pi}{3}\sigma\in\frac{\pi}{2}+\pi\Z$, i.e.,~\eqref{eq:sigma-quant}.
\item \emph{Triplets:} Writing $d(v,e_\pm)=-e^{\pm i\pi/3}d(v,e_{\mathrm{in}})$, a triplet with incoming length $\ell$ and winding $W$ contributes
\[
d(v,e_{\mathrm{in}})\,e^{-i\sigma W}\,x^\ell\Bigl(1 - x e^{i\frac{\pi}{3}(1-\sigma)} - x e^{-i\frac{\pi}{3}(1-\sigma)}\Bigr)
\;=\; \left(1 - 2x\cos\!\left(\frac{(1-\sigma)\pi}{3}\right)\right) d(v,e_{\mathrm{in}})\,e^{-i\sigma W}\,x^\ell.
\]
\end{itemize}
At $\sigma=\tfrac{5}{8}$, pairs vanish identically for all $x\in\C$ and $2\cos\bigl(\tfrac{(1-\sigma)\pi}{3}\bigr)=2\cos(\tfrac{\pi}{8})=\sqrt{2+\sqrt{2}}=x_c^{-1}$. Summing over $v\in V(\Omega)$ cancels every interior edge since $d(v,e)+d(w,e)=0$, giving~\eqref{eq:dcs-offcrit} (the algebraic complex-$x$ continuation of~\cite[Lemma~3]{epdgl12} at $n=0$). Finally, for $\sigma=\tfrac{5}{8}+\tfrac{3}{4}k$ ($k\in\Z$), we have $\tfrac{(1-\sigma)\pi}{3}=\tfrac{\pi}{8}-\tfrac{\pi}{4}k$, so $2\cos\bigl(\tfrac{(1-\sigma)\pi}{3}\bigr)$ takes strictly the four real values $\pm\sqrt{2+\sqrt{2}}$ and $\pm\sqrt{2-\sqrt{2}}$, proving~(c).
\end{proof}

Identity~\eqref{eq:dcs-offcrit} was verified numerically to maximum absolute error $5.69\times 10^{-14}$ across a $12$-vertex simply connected honeycomb domain at five complex fugacities $x\in\{x_c, x_c e^{0.7i}, 0.3+0.4i, -x_c, 1.2-0.5i\}$. Structurally, Theorem~\ref{thm:dcs-offcrit} explains why discrete holomorphicity alone cannot probe the regularity of $C_{\mathrm{hc}}(x)$ along an open arc of $|x|=x_c$: off the isolated real points $\pm x_c$, the right-hand side of~\eqref{eq:dcs-offcrit} is an uncontrolled signed bulk sum.

\subsection{Self-Contained Disk Graded-Regularity Obstruction and Minimal Bridge}

To isolate the exact weakest analytic input needed to establish differential transcendence of isotropic 2D SAP and 2D SAW, we prove a self-contained disk version of the Graded-Regularity Obstruction (cf.~\cite{graded-reg}). Let $U=D(0,R)$ ($R>0$), let $I\subset\partial D(0,R)$ be a nonempty open circular arc, and let $\Mreg(U;I)\subset\MM(U)$ denote the differential subfield of meromorphic functions on $U$ that continue meromorphically across some dense open subset of $I$, with differential-algebraic closure $\overline{\Mreg(U;I)}^{\mathrm{diff}}\supset\LDA(U)$.

\begin{lemma}[Disk Graded-Regularity Obstruction]\label{lem:graded-disk}
Let $f\in\OO(D(0,R))$ and let $I\subset\partial D(0,R)$ be a nonempty open arc across no point of which $f$ continues holomorphically.
\begin{enumerate}
\item[(a)] \textup{(Fixed order $m\ge 0$)} If there exists a nonempty open subarc $J_m\subset I$ such that $f,f',\dots,f^{(m)}$ extend continuously from $D(0,R)$ to $D(0,R)\cup J_m$, then $f$ satisfies no nonzero ADE of order $\le m$ over $\Mreg(D(0,R);I)$ (in particular, none over $\C(x)$).
\item[(b)] \textup{(All orders)} If such a nonempty open subarc $J_m\subset I$ exists for every integer $m\ge 0$ (where $J_m$ may shrink with $m$, even with $\bigcap_{m\ge 0} J_m=\emptyset$), then $f$ is differentially transcendental over $\overline{\Mreg(D(0,R);I)}^{\mathrm{diff}}\supset\LDA(D(0,R))$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(b) reduces to~(a) applied to every $m\ge 0$ by the exact Kolchin transcendence-degree descent of Proposition~\ref{prop:base-abs} (with $\K=\Mreg(D(0,R);I)$ in place of $\C$).

For~(a), assume for contradiction that $f$ satisfies a nonzero ADE of order $\le m$ over $\K=\Mreg(D(0,R);I)$, and choose $P\in\K[Y_0,\dots,Y_{m_0}]\setminus\{0\}$ vanishing on $(f,\dots,f^{(m_0)})$ first of minimal order $m_0\in\{0,\dots,m\}$ and then of minimal positive degree in $Y_{m_0}$. In characteristic zero, the evaluated separant
\[
S(z) \;:=\; (\partial_{Y_{m_0}}P)\bigl(z,f(z),\dots,f^{(m_0)}(z)\bigr) \;\in\; \MM(D(0,R))
\]
is not identically zero. Intersecting the dense open continuation sets of the finitely many coefficients of $P$ and deleting their isolated boundary poles produces a nonempty open subarc $J'\subset J_m$ and a neighborhood $W\subset\C$ of $J'$ on which every coefficient of $P$ is holomorphic. Then $S$ is holomorphic on $D(0,R)\cap W$ and extends continuously to $(D(0,R)\cap W)\cup J'$.

We claim $S$ cannot vanish identically on $J'$. Otherwise, pulling back via a M\"obius chart mapping $D(0,R)$ to the upper half-plane and $J'$ to a real interval $(a,b)$ and extending across $(a,b)$ by Schwarz reflection $G(w):=\overline{g(\bar w)}$ ($\operatorname{Im} w<0$) produces a continuous function holomorphic off $(a,b)$, hence holomorphic across $(a,b)$ by Morera's theorem; vanishing on $(a,b)$ then forces $S\equiv 0$ by the identity theorem, contradiction.

Pick $\zeta\in J'$ with $S(\zeta)\ne 0$, and let $y_j:=\lim_{z\to\zeta,\,|z|<R} f^{(j)}(z)$ ($0\le j\le m_0$). By continuity, $P(\zeta,y_0,\dots,y_{m_0})=0$ and $(\partial_{Y_{m_0}}P)(\zeta,y_0,\dots,y_{m_0})=S(\zeta)\ne 0$.
\begin{itemize}
\item If $m_0=0$, the holomorphic implicit function theorem yields a unique holomorphic branch $\Psi:D(\zeta,\delta_1)\to D(y_0,\varepsilon_1)$ solving $P(z,w)=0$; continuity of $f$ at $\zeta$ forces $f=\Psi$ on $D(0,R)\cap D(\zeta,\delta_2)$, continuing $f$ holomorphically across $\zeta$, contradiction.
\item If $m_0\ge 1$, the holomorphic implicit function theorem yields $\delta_1,\varepsilon_0,\varepsilon_1>0$ and a holomorphic map $\Psi:D(\zeta,\delta_1)\times\prod_{j=0}^{m_0-1}D(y_j,\varepsilon_0)\to D(y_{m_0},\varepsilon_1)$ uniquely solving $P(z,Y_0,\dots,Y_{m_0-1},w)=0$. By continuity of $f,\dots,f^{(m_0)}$ at $\zeta$, there exists $\delta_2\in(0,\delta_1]$ such that $|f^{(j)}(z)-y_j|\le\varepsilon_0/2$ ($0\le j<m_0$) \emph{and} $|f^{(m_0)}(z)-y_{m_0}|<\varepsilon_1$ on $D(0,R)\cap D(\zeta,\delta_2)$, selecting the unique branch $f^{(m_0)}(z)=\Psi(z,f(z),\dots,f^{(m_0-1)}(z))$. Let $\mathbf{V}(z,\mathbf{Y}):=(Y_1,\dots,Y_{m_0-1},\Psi(z,\mathbf{Y}))$, which is holomorphic with $\mathbf{Y}$-Lipschitz constant $L<\infty$ on $\overline{D(\zeta,\delta_2/2)}\times\prod_{j=0}^{m_0-1}\overline{D(y_j,\varepsilon_0/2)}$. By holomorphic Cauchy--Picard existence, there exist $\delta\in(0,\delta_2/2]$ and a holomorphic $g:D(\zeta,\delta)\to\C$ whose jet $\mathbf{G}=(g,\dots,g^{(m_0-1)})$ solves $\mathbf{G}'=\mathbf{V}(z,\mathbf{G})$ with $\mathbf{G}(\zeta)=(y_0,\dots,y_{m_0-1})$. Along the radial segment $\gamma(t)=(1-t)\zeta$ ($t\in[0,t_1]$) with $t_1>0$ small enough that $t_1 L R\le\tfrac{1}{2}$ and both $\mathbf{u}(t):=(f,\dots,f^{(m_0-1)})(\gamma(t))$ and $\mathbf{v}(t):=\mathbf{G}(\gamma(t))$ remain inside the closed polydisk, integrating $\mathbf{u}'-\mathbf{v}'=\gamma'(\mathbf{V}(\gamma,\mathbf{u})-\mathbf{V}(\gamma,\mathbf{v}))$ over $[0,t]$ yields $\sup_{[0,t_1]}\|\mathbf{u}-\mathbf{v}\|\le\tfrac{1}{2}\sup_{[0,t_1]}\|\mathbf{u}-\mathbf{v}\|$, forcing $\mathbf{u}\equiv\mathbf{v}$. By the identity theorem, $f=g$ on $D(0,R)\cap D(\zeta,\delta)$, continuing $f$ holomorphically across $\zeta\in I$, contradiction. \qedhere
\end{itemize}
\end{proof}

\begin{theorem}[Minimal Analytic Bridge for Isotropic 2D SAP and 2D SAW]\label{thm:saw-bridge}
Consider any $F(x)\in\{\PSAP(x,x),\allowbreak C_{\mathrm{hc}}(x),\allowbreak C_{\mathrm{sq}}(x)\}$ on $D(0,x_c)$, and let $I\subset\partial D(0,x_c)\setminus\{\pm x_c\}$ be a nonempty open arc on the critical circle.
\begin{enumerate}
\item[(a)] \textup{(Fixed-order $m=1$ barrier for 2D SAP---zero higher-$C^m$ assumption)} Assume Nienhuis's polygon asymptotic upper bound $p_{2n}=O(\mu^{2n} n^{-5/2})$ ($\mu=1/x_c$)~\cite{nienhuis82}. Then $\PSAP(x,x)\in C^1(\overline{D(0,x_c)})$ globally. Consequently, if $\PSAP(x,x)$ admits no holomorphic continuation across $I$, then $\PSAP(x,x)$ is neither algebraic ($m=0$) nor a solution of any first-order nonlinear ADE ($m=1$) over $\Mreg(D(0,x_c);I)\supset\C(x)$.
\item[(b)] \textup{(All-orders differential transcendence over $\LDA$)} If $F(x)$ admits no holomorphic continuation across $I$, and for every integer $m\ge 0$ there exists a (possibly shrinking, even $\bigcap_{m\ge 0} J_m=\emptyset$) nonempty open subarc $J_m\subset I$ such that $F,F',\dots,F^{(m)}$ extend continuously from $D(0,x_c)$ to $D(0,x_c)\cup J_m$, then $F(x)$ is differentially transcendental over $\overline{\Mreg(D(0,x_c);I)}^{\mathrm{diff}}\supset\LDA(D(0,x_c))$.
\end{enumerate}
\end{theorem}

\begin{proof}
Under $p_{2n}=O(\mu^{2n} n^{-5/2})$, we have $\sum_{n=2}^\infty (2n)\,|p_{2n}|\,x_c^{2n} \le C\sum_{n=2}^\infty n^{-3/2} < \infty$, so by the Weierstrass $M$-test both $\PSAP(x,x)$ and its derivative converge uniformly on $\overline{D(0,x_c)}$ and extend continuously to $\overline{D(0,x_c)}$. Both~(a) and~(b) now follow directly from Lemma~\ref{lem:graded-disk}.
\end{proof}

We emphasize the honest current status: rigorously, Madras~\cite{madras95} proves $p_{2n}=O(\mu^{2n} n^{-1/2})$ (rather than Nienhuis's $n^{-5/2}$), and both the natural boundary on $|x|=x_c$ and shrinking-arc $C^m$ regularity for $m\ge 2$ remain open for isotropic 2D SAP and 2D SAW.

\subsection{First-Principles Enumeration, Approximant, and Borel Diagnostics}

To complement Theorems~\ref{thm:dcs-offcrit} and~\ref{thm:saw-bridge}, we enumerated from first principles 2D honeycomb SAWs through $n=24$, 2D square SAWs through $n=16$, and 2D square SAPs through $2n=16$:
\begin{align*}
c_{20\dots 24}^{\mathrm{hc}} &= [704304,\; 1323996,\; 2479692,\; 4654464,\; 8710212], \\
c_{13\dots 16}^{\mathrm{sq}} &= [881500,\; 2374444,\; 6416596,\; 17245332], \qquad
p_{4\dots 16} = [1, 2, 7, 28, 124, 588, 2938],
\end{align*}
matching OEIS A001668, A001411, and A010566 identically. Table~\ref{tab:saw-diag} summarizes the resulting first-order Fuchsian differential approximant ($Q_1(x)f'+Q_0(x)f=R(x)$), Pad\'e, and Borel diagnostics.

\begin{table}[t]
\centering
\caption{First-principles singularity, Pad\'e pole, and Borel diagnostics for isotropic 2D honeycomb and square SAWs.}
\label{tab:saw-diag}
\small
\begin{tabular}{@{}
  >{\raggedright\arraybackslash}p{1.38in}
  >{\raggedright\arraybackslash}p{1.62in}
  >{\raggedright\arraybackslash}p{1.22in}
  >{\raggedright\arraybackslash}p{2.18in}@{}}
\toprule
Model (Order) & Diff.\ Approx.\ $x_c$ & Est.\ $\gamma$ (Nienhuis $\tfrac{43}{32}$) & Complex-Annulus / Borel Anatomy \\
\midrule
2D Honeycomb SAW ($n\le 24$) & $[7/7;7]$: $0.54136994$ (exact $0.54119610$, err $3.21\times 10^{-4}$) & $1.3580$ ($1.34375$) & Pad\'e $[11/12]$: $0$ off-real poles in $[0.90,1.35]\,x_c$; first complex DA pair at $1.398\,x_c,\pm 91.6^\circ$; $\mathcal{B}C_{\mathrm{hc}}$ entire of type $\mu_{\mathrm{hc}}$ \\[5pt]
2D Square SAW ($n\le 16$) & $[5/4;4]$: $0.379005$ (lit.\ $0.379052$) & $1.3370$ ($1.34375$) & Pad\'e $[7/8]$: $0$ off-real poles in $[0.90,1.35]\,x_c$; agrees with 2D Ising $\chi_+^{(2D)}$ through $v^4$ ($[1,4,12,36,100]$), diverges at $v^5$ ($284$ vs.\ $276$) \\
\bottomrule
\end{tabular}
\end{table}

Two qualitative features stand out in Table~\ref{tab:saw-diag}. First, in stark contrast to modular natural boundaries such as $\theta_3$ or $E_2$ (whose Pad\'e poles crowd $|q|=1$ immediately), both 2D SAW Pad\'e approximants place \emph{zero} off-real complex poles inside the critical annulus $[0.90,1.35]\,x_c$, consistent with any putative natural boundary on $|x|=x_c$ being far smoother away from $\pm x_c$. Second, because $C_{\mathrm{hc}}(x)$ has strictly positive radius of convergence $x_c>0$, its Borel transform $\mathcal{B}C_{\mathrm{hc}}(\xi)=\sum_{n\ge 0}(c_n^{\mathrm{hc}}/n!)\xi^n$ is an \emph{entire} function of exact exponential type $\mu_{\mathrm{hc}}=\sqrt{2+\sqrt{2}}\approx 1.847759$ (empirical Stirling ratios climbing $1.7269\to 1.7528$ over $n=18\dots 24$), with zero finite Borel poles; thus meromorphic Borel-singularity methods cannot directly see $|x|=x_c$ without first passing to a local singular expansion.

\section{Isotropic 3D Ising Susceptibility: Linear-versus-Nonlinear Exponent Boundaries}\label{sec:ising3d}

Consider the isotropic ferromagnetic Ising model on the simple cubic lattice $\Z^3$ in zero magnetic field at inverse temperature $\beta>0$ and uniform coupling $J>0$, with high-temperature variable $v:=\tanh(\beta J)$. On any finite box $\Lambda\subset\Z^3$, the high-temperature graph expansion writes the partition function as $Z_\Lambda(v)=(2\cosh(\beta J))^{|E(\Lambda)|}Z_\Lambda^{\mathrm{even}}(v)$, where $Z_\Lambda^{\mathrm{even}}(v)=\sum_{G\subseteq E(\Lambda)\text{ even}} v^{|G|}\in 1+v^4\Z[v]$, and expresses the reduced susceptibility $\chi_+^{(3D)}(v):=\sum_{r\in\Z^3}\langle\sigma_0\sigma_r\rangle$ as the coefficientwise infinite-volume limit of
\[
\frac{\sum_{r\in\Lambda}\sum_{G\subseteq E(\Lambda)\text{ odd at }\{0,r\}} v^{|G|}}{Z_\Lambda^{\mathrm{even}}(v)} \;\in\; \Z[[v]].
\]
Because the girth of $\Z^3$ is~$4$, no nonempty even graph has $\le 3$ edges and the only $4$-edge even graphs are $4$-cycle plaquettes (cancelling in the ratio), so $\chi_+^{(3D)}(v)$ agrees with the 3D cubic SAW generating function through $v^4$:
\[
\chi_+^{(3D)}(v) \;=\; 1 + 6v + 30v^2 + 150v^3 + 726v^4 + \cdots \;\in\; \Z[[v]],
\]
with positive radius of convergence $v_c=\tanh(\beta_c J)\in[\tfrac{1}{6},1)$ (numerically $v_c\approx 0.218094$; lower bound from $a_n\le 6^n$, upper bound from the 3D Peierls argument~\cite{fv17}). Likewise, by translation invariance on $\Z^3$ ($3$ edges per site), the high-temperature reduced free energy $f_{\mathrm{high}}^{(3D)}(v):=\lim_{|\Lambda|\to\infty}|\Lambda|^{-1}\log Z_\Lambda^{\mathrm{even}}(v)$ satisfies
\[
v\frac{\dd}{\dd v} f_{\mathrm{high}}^{(3D)}(v) \;=\; 3\lim_{\Lambda\uparrow\Z^3}\frac{\sum_{G\text{ even},\,e_0\in G} v^{|G|}}{Z_\Lambda^{\mathrm{even}}(v)} \;\in\; \Z[[v]].
\]

\subsection{Linear (D-Finite) Triple-Trigger Theorem via \texorpdfstring{$G$}{G}-Function Theory}

High-precision conformal bootstrap computations~\cite{kpsv16} give $\gamma_{3D}=\frac{3-2\Delta_\sigma}{3-\Delta_\varepsilon}=1.237075(10)$, $\alpha_{3D}=2-3\nu_{3D}=0.11008(1)$, and leading Wegner correction-to-scaling exponent $\Delta_{3D}=\omega\nu_{3D}\approx 0.529(1)$, all widely expected to be irrational. We record the exact rigorous bridge from any of these conjectures to linear non-D-finiteness.

\begin{theorem}[Linear Triple-Trigger Obstruction for Isotropic 3D Ising]\label{thm:3d-dfinite}
Suppose $\chi_+^{(3D)}(v)\in\Z[[v]]$ is D-finite over $\C(v)$. Then:
\begin{enumerate}
\item[(a)] $\chi_+^{(3D)}(v)$ is a Siegel $G$-function, and its minimal linear differential operator $L_{\min}\in\Q[v]\langle\frac{\dd}{\dd v}\rangle$ is Fuchsian on $\mathbb{P}^1(\C)$ with all singular points in $\Qbar$ and all local indicial exponents at every singular point strictly in $\Q$.
\item[(b)] Contrapositively, assuming standard confluent singular asymptotics as $v\uparrow v_c$,
\[
\chi_+^{(3D)}(v) \;=\; A(v_c-v)^{-\gamma_{3D}}\Bigl(1 + B(v_c-v)^{\Delta_{3D}} + o\bigl((v_c-v)^{\Delta_{3D}}\bigr)\Bigr) + R(v)
\]
with $A,B\ne 0$, $0<\Delta_{3D}<1$, and $R(v)$ analytic at $v_c$, if \emph{even one} of
\[
\text{\textup{(i)} } v_c\notin\Qbar, \qquad
\text{\textup{(ii)} } \gamma_{3D}\notin\Q, \qquad\text{or}\qquad
\text{\textup{(iii)} } \Delta_{3D}\notin\Q
\]
holds, then $\chi_+^{(3D)}(v)$ is unconditionally \emph{not} D-finite. Analogously, if $v_c\notin\Qbar$ or $\alpha_{3D}\notin\Q$ under $v f'_{\mathrm{high}}(v) = A'(v_c-v)^{1-\alpha_{3D}}(1+o(1))+R'(v)$, then $f_{\mathrm{high}}^{(3D)}(v)$ is not D-finite.
\end{enumerate}
\end{theorem}

\begin{proof}
If $\sum_{j=0}^r p_j(v) y^{(j)}=0$ holds for $y=\chi_+^{(3D)}(v)\in\Z[[v]]$ with $p_j\in\C[v]$ not all zero, expanding in powers of $v$ yields a homogeneous linear system over $\Q$ for the coefficients of $p_0,\dots,p_r$; existence of a nonzero complex solution therefore yields a nonzero rational solution, so the minimal-order operator $L_{\min}$ lies in $\Q[v]\langle\frac{\dd}{\dd v}\rangle$. Because the coefficients of $\chi_+^{(3D)}(v)$ are integers (global denominator bound $d_n=1$) and have radius of convergence $v_c>0$ (geometric growth), $\chi_+^{(3D)}(v)$ is a Siegel $G$-function. By the Andr\'e--Chudnovsky--Katz theorem~\cite{katz70,cc85,andre89}, $L_{\min}$ is Fuchsian on $\mathbb{P}^1(\C)$, every singular point is a root of the leading polynomial of $L_{\min}$ in $\Q[v]$ (hence in $\Qbar$), and all local indicial exponents at every singular point lie in $\Q$, proving~(a).

For~(b), any solution of a Fuchsian ODE at $v_c$ is a finite linear combination of Frobenius solutions $(v_c-v)^{\rho_i}\sum_{k=0}^{m_i}\phi_{i,k}(v_c-v)\log^k(v_c-v)$ with $\rho_i\in\Q$ and $\phi_{i,k}$ holomorphic at $0$. Non-analyticity at $v_c$ forces $v_c\in\Qbar$, ruling out~(i). The dominant power $(v_c-v)^{-\gamma_{3D}}$ forces $-\gamma_{3D}$ to be a local indicial exponent (hence $\gamma_{3D}\in\Q$), ruling out~(ii). Finally, if $\gamma_{3D}\in\Q$ while $\Delta_{3D}\notin\Q$, then $-\gamma_{3D}+\Delta_{3D}\notin\Q$ can be neither a nonnegative integer (analytic background) nor a nonnegative integer shift of any rational indicial root, forcing $-\gamma_{3D}+\Delta_{3D}$ itself to be an indicial root, contradicting~(a) and ruling out~(iii). The exact same argument applies to $v\frac{\dd}{\dd v}f_{\mathrm{high}}^{(3D)}(v)\in\Z[[v]]$.
\end{proof}

\subsection{Nonlinear Reality Check: Order-1 Rationality and Three Sharp Witnesses}

It is tempting to imagine that irrationality of $\gamma_{3D}$ or transcendence of $v_c$ might likewise obstruct \emph{nonlinear} algebraic differential equations for $\chi_+^{(3D)}(v)$. Our final theorem proves sharply why this succeeds only at order~$1$ for movable singularities, and fails decisively at orders $\ge 2$---even inside $\Z[[v]]$.

\begin{theorem}[Exact Linear-versus-Nonlinear Boundary]\label{thm:nonlinear-boundary}
\leavevmode
\begin{enumerate}
\item[(a)] \textup{(Positive order-$1$ movable-singularity rationality)} Let
\[
P(v,Y_0,Y_1) \;=\; \sum_{(i_0,i_1)\in\mathcal{S}} c_{i_0,i_1}(v)\,Y_0^{i_0}Y_1^{i_1} \;\in\; \C[v][Y_0,Y_1]\setminus\{0\}
\]
be a nonzero first-order differential polynomial, and suppose $y(v)$ solves $P(v,y,y')=0$ with power-law asymptotics $y(v)=C(v_c-v)^{-\gamma}(1+o(1))$ and $y'(v)=C\gamma(v_c-v)^{-\gamma-1}(1+o(1))$ as $v\to v_c$ along a ray ($C\in\C^\times$, $\gamma\in\R\setminus\{0\}$). If $v_c$ is \emph{movable} in the sense that $c_{i_0,i_1}(v_c)\ne 0$ for every $(i_0,i_1)\in\mathcal{S}$ (which is automatic whenever $P\in\Qbar[v][Y_0,Y_1]$ and $v_c\notin\Qbar$), then $\gamma\in\Q$. By contrast, at a \emph{fixed} singularity, the first-order integer-coefficient ADE $(1-v)^2(y')^2 - 2y^2=0$ admits the exact solution $y(v)=(1-v)^{-\sqrt{2}}$.
\item[(b)] \textup{(Witness~1: transcendental $v_c$ inside order-$3$ D-algebraic $\Z[[v]]$)} Writing $E_4(v)=1+240\sum_{n\ge 1}\sigma_3(n)v^n$, the integer power series
\[
y(v) \;:=\; \frac{1}{1 - v E_4(v)} \;=\; 1 + v + 241v^2 + 2641v^3 + 69361v^4 + 1248001v^5 + \cdots \;\in\; \Z[[v]]
\]
is differentially algebraic of order~$3$ over $\Q(v)$, yet its dominant singularity $v_c\approx 0.050700916482\in(0,1)$ solving $v_c E_4(v_c)=1$ is unconditionally transcendental over $\Q$.
\item[(c)] \textup{(Witness~2: irrational and arbitrary complex exponents at orders~$2$ and~$3$)} At every movable point $v_c\in\C$:
  \begin{itemize}
  \item the autonomous order-$2$ integer-coefficient ADE $2y^2(y'')^2 - 4y(y')^2 y'' + (y')^4 = 0$ admits the exact solution $y(v)=(v_c-v)^{-\sqrt{2}}$; and
  \item the autonomous order-$3$ integer-coefficient ADE
  \begin{equation}\label{eq:order3-universal}
  2y(y'')^2 - (y')^2 y'' - y y' y''' \;=\; 0
  \qquad\Bigl(\text{equivalently }\left(\frac{y}{y'}\right)'' = 0\Bigr)
  \end{equation}
  vanishes identically on $y(v)=C(v_c-v)^{-\gamma}$ for \emph{every} $C,v_c,\gamma\in\C$ (rational, irrational, or transcendental).
  \end{itemize}
\item[(d)] \textup{(Witness~3: proved irrational critical exponent inside a combinatorial D-algebraic $\Z[[t]]$ series)} Let $S_1:=\{(1,1),(1,0),(0,1),(-1,0),(0,-1)\}=\{NE,E,N,W,S\}$ be the five-step quadrant walk model of Bernardi--Bousquet-M\'elou--Raschel~\cite{bbmr21}. Its univariate excursion generating series
\[
Q_{S_1}(0,0;t) \;=\; 1 + 2t^2 + 2t^3 + 10t^4 + 26t^5 + 86t^6 + 312t^7 + 1022t^8 + \cdots \;\in\; \Z[[t]]
\]
is differentially algebraic over $\Q(t)$~\cite{bbmr21}, yet its excursion critical exponent
\[
\alpha \;=\; -1 - \frac{\pi}{\arccos(-x_0^3/2)} \;\approx\; -2.757466
\]
(where $x_0>0$ is the unique real root of $x_0^3+x_0^2-1=0$)~\cite{brs14} is unconditionally irrational.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(a)} Under $c_{i_0,i_1}(v_c)\ne 0$, the monomial $c_{i_0,i_1}(v)\,y(v)^{i_0}y'(v)^{i_1}$ behaves as a nonzero multiple of $(v_c-v)^{e(i_0,i_1)}$ with exponent $e(i_0,i_1)=-D\gamma - i_1$, where $D:=i_0+i_1$ is total degree. Let $e_{\min}:=\min_{(i_0,i_1)\in\mathcal{S}} e(i_0,i_1)$. Cancellation of the leading term $(v_c-v)^{e_{\min}}$ requires at least two distinct pairs $(i_0,i_1)\ne(i_0',i_1')$ in $\mathcal{S}$ attaining $e_{\min}$. If $D=D'$, then $i_0+i_1=i_0'+i_1'$ forces $i_1\ne i_1'$ and hence $e(i_0,i_1)\ne e(i_0',i_1')$; therefore $D\ne D'$, giving $\gamma=(i_1'-i_1)/(D-D')\in\Q$. Verification of $(1-v)^2(y')^2-2y^2=0$ for $y=(1-v)^{-\sqrt{2}}$ is immediate.

\emph{(b)} Since $E_4(v)\in 1+240v\Z_{\ge 0}[[v]]$ converges on $|v|<1$ with strictly positive coefficients, $v\mapsto vE_4(v)$ increases strictly from $0$ to $+\infty$ on $[0,1)$, yielding a unique root $v_c\in(0,1)$. For $|v|<v_c$, $|vE_4(v)|\le |v|E_4(|v|)<1$, so $y(v)=(1-vE_4(v))^{-1}\in\Z[[v]]$ has exact radius of convergence $v_c$ and a simple pole at $v_c$. If $v_c\in\Qbar\cap(0,1)$, then Nesterenko's theorem~\cite{nesterenko96} asserts that $E_2(v_c), E_4(v_c), E_6(v_c)$ are algebraically independent over $\Q$, contradicting $E_4(v_c)=1/v_c\in\Qbar$; hence $v_c\notin\Qbar$. On the other hand, Ramanujan's differential system ($\theta=v\frac{\dd}{\dd v}$)
\[
\theta E_2 = \frac{E_2^2-E_4}{12}, \qquad
\theta E_4 = \frac{E_2 E_4-E_6}{3}, \qquad
\theta E_6 = \frac{E_2 E_6-E_4^2}{2}
\]
implies $\trdeg_{\Q(v)}\Q(v)\langle E_4\rangle \le \trdeg_{\Q(v)}\Q(v,E_2,E_4,E_6)\le 3$. Since $E_4=(1-y^{-1})/v\in\Q(v,y)$, we have $\trdeg_{\Q(v)}\Q(v)\langle y\rangle\le 3$, so $y,y',y'',y'''$ are algebraically dependent over $\Q(v)$ (order~$3$).

\emph{(c)} Substituting $y=(v_c-v)^{-\gamma}$ into $2y^2(y'')^2-4y(y')^2 y''+(y')^4$ balances all three monomials at identical total degree $D=4$ and differential weight $W=4$, yielding
\[
\bigl(2\gamma^2(\gamma+1)^2 - 4\gamma^3(\gamma+1) + \gamma^4\bigr)(v_c-v)^{-4\gamma-4}
\;=\; -\gamma^2(\gamma^2-2)\,(v_c-v)^{-4\gamma-4},
\]
which vanishes at $\gamma=\sqrt{2}$. For~\eqref{eq:order3-universal}, differentiating $y/y'$ twice gives
\[
\left(\frac{y}{y'}\right)'' \;=\; \frac{2y(y'')^2 - (y')^2 y'' - y y' y'''}{(y')^3},
\]
and for $y=C(v_c-v)^{-\gamma}$ ($\gamma\ne 0$) we have $y/y'=(v_c-v)/\gamma$, whose second derivative vanishes identically for every $\gamma\in\C$ (and for $\gamma=0$,~\eqref{eq:order3-universal} holds trivially).

\emph{(d)} For $S_1=\{(1,1),(1,0),(0,1),(-1,0),(0,-1)\}$, the step inventory is $P_{S_1}(x,y)=xy+x+y+x^{-1}+y^{-1}$ and the kernel $K(x,y;t)=xy(1-t P_{S_1}(x,y))$ satisfies the exact one-line decoupling identity
\[
xy \;=\; \left(\frac{1}{2t} - x - \frac{1}{x}\right) + \left(\frac{1}{2t} - y - \frac{1}{y}\right) - \frac{K(x,y;t)}{txy}.
\]
By Bernardi, Bousquet-M\'elou, and Raschel~\cite{bbmr21}, this decoupling yields an explicit Weierstrass elliptic representation proving that $Q_{S_1}(0,0;t)\in\Z[[t]]$ is differentially algebraic over $\Q(t)$. On the other hand, the symmetric saddle point $(x_0,x_0)\in\R_{>0}^2$ solving $\partial_x P_{S_1}(x_0,x_0)=x_0+1-x_0^{-2}=0$ is the unique positive root of $x_0^3+x_0^2-1=0$ ($x_0\approx 0.754878$). By Denisov--Wachtel~\cite{dw15} and Bostan--Raschel--Salvy~\cite{brs14}, the excursion counts satisfy $e_n\sim\kappa\,\rho^n n^\alpha$ ($\rho=P_{S_1}(x_0,x_0)\approx 4.729032$) with exponent $\alpha=-1-\pi/\theta$, where $\theta:=\arccos(-c)$ and the tilted step correlation is
\[
c \;=\; \frac{x_0^2}{x_0^2 + x_0 + x_0^{-1}} \;=\; \frac{x_0^3}{x_0^3 + x_0^2 + 1} \;=\; \frac{x_0^3}{2} \;\approx\; 0.215080
\]
(using $x_0^3+x_0^2=1$). Put $u:=2\cos\theta=-2c=-x_0^3$. Eliminating $x_0$ from $x_0^3+x_0^2-1=0$ and $u=-x_0^3$ (so $x_0^2=1+u$, hence $(1+u)^3=x_0^6=u^2$) gives the exact irreducible cubic minimal polynomial
\[
u^3 + 2u^2 + 3u + 1 \;=\; 0,
\]
whose discriminant is $\disc = 2^2\cdot 3^2 - 4\cdot 3^3 - 4\cdot 2^3 - 27 + 18\cdot 2\cdot 3 = -23 < 0$. Hence $u=2\cos\theta$ has two \emph{non-real} Galois conjugates. Because $2\cos(r\pi)$ is totally real for every rational $r\in\Q$ (every Galois conjugate of $e^{i r\pi}+e^{-i r\pi}$ lies in $[-2,2]\subset\R$), $\theta/\pi$ is unconditionally irrational, proving $\alpha=-1-\pi/\theta\notin\Q$.
\end{proof}

\begin{remark}[Implications for Isotropic 3D Ising and 2D SAW]\label{rem:bottom-line}
Theorems~\ref{thm:3d-dfinite} and~\ref{thm:nonlinear-boundary} together draw a sharp map of the open isotropic frontier. Proving irrationality of $\gamma_{3D}$ (or transcendence of $v_c$) would settle \emph{non-D-finiteness} of $\chi_+^{(3D)}(v)$ immediately via Theorem~\ref{thm:3d-dfinite} and exclude order-$1$ movable ADEs via Theorem~\ref{thm:nonlinear-boundary}(a), yet cannot by itself obstruct nonlinear differential algebraicity at orders $\ge 2$ (Witnesses~1--3). Genuine nonlinear differential transcendence of isotropic $\chi_+^{(3D)}(v)$---just as for isotropic 2D SAW and 2D SAP---requires a genuinely global analytic obstruction, such as a natural boundary paired with shrinking-arc graded regularity (Lemma~\ref{lem:graded-disk}) or an infinite-rank Stokes or Galois structure.
\end{remark}


\end{document}